\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=28mm,top=27mm,bottom=26mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,newtxtext,newtxmath,microtype,booktabs}
\usepackage{xcolor}
\definecolor{link}{HTML}{124E6B}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksdepth=3,
  pdfauthor={Chung Pang Mok and Satyabrat Sahoo},
  pdftitle={The Fermat Equation over Cyclotomic Fields}]{hyperref}
\usepackage{fancyhdr}
\newtheorem{main}{Theorem}[section]
\newtheorem{lemma}[main]{Lemma}
\newtheorem{proposition}[main]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[main]{Remark}
\theoremstyle{definition}
\newtheorem{openquestion}[main]{Open Question}
\newtheorem{conjecture}[main]{Conjecture}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathcal A}

\newcommand{\q}{\mathfrak q}
\newcommand{\OO}{\mathcal O}
\newcommand{\N}{\mathrm N}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\eps}{\varepsilon}
\newcommand{\K}{\Q(\zeta_{p})}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\UU}{\mathcal U}
\newcommand{\SSS}{\mathcal S}

\newcommand{\Fbar}{\overline{\F}_q}
\begin{document}
\title{\large The Fermat Equation over Cyclotomic Fields}
\author{Chung Pang Mok}
\address[Chung Pang Mok]{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China}
\email{cpmok@simis.cn}
\author{Satyabrat Sahoo}
\address[Satyabrat Sahoo]{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai 200433, China}
\email{sahoos@simis.cn}
\thanks{Satyabrat Sahoo is the corresponding author.}
\dedicatory{\upshape December 26, 2026}
\begin{abstract}
For each prime \(p\) with \(5\le p\le31\), we prove that the
Fermat equation \(x^n+y^n=z^n\) has no nontrivial solutions over
the cyclotomic field \(\mathbb{Q}(\zeta_p)\) for all integer exponents \(n\ge5\).
Over \(\mathbb{Q}(\zeta_{13})\), this holds for all integers \(n\ge3\).
For any prime \(p\ge5\), we also prove that the Fermat equation
\(x^n+y^n=z^n\) has no nontrivial solutions over
\(\mathbb{Q}(\zeta_p)\) for all integers \(n\ge1000+141\log p\).
For all sufficiently large safe primes \(p=2r+1\) with \(r\) prime,
we prove the same conclusion for all prime exponents
\(n\ge68\log p/\log\log p\).
Our proofs rely on a height inequality for nontrivial solutions of the
Fermat equation over \(\mathbb{Q}(\zeta_p)\), which we derive from
the spectral inequality in OpenAI's Lean proof of Beal's conjecture.
\end{abstract}
\maketitle
\thispagestyle{plain}
\section{Introduction}
We say that a solution \((x,y,z)\) of the Fermat equation \(x^n+y^n=z^n\)
is \emph{trivial} if \(xyz=0\) and \emph{nontrivial} otherwise.
Fermat's Last Theorem, established in the work of Wiles and
Taylor~\cite{Wiles,TW}, asserts that all solutions over \(\Z\)
are trivial for every integer \(n\ge3\). The same holds over \(\Q\)
by clearing denominators.

What happens when we adjoin roots of unity to \(\Q\)?
Let \(\zeta_m\) denote a primitive \(m\)-th root of unity.
Already for \(n=4\), the answer depends on the field.
Aigner's example~\cite[p.~228]{Aig4} lies in
\(\Q(\sqrt{-7})\subset\Q(\zeta_7)\) and satisfies
\[
  \left(\frac{1+\sqrt{-7}}{2}\right)^4+
  \left(\frac{1-\sqrt{-7}}{2}\right)^4=1.
\]
We fix a prime \(p\ge5\), put \(K=\Q(\zeta_p)\), and ask
for which integers \(n\ge3\) the Fermat equation admits a nontrivial
solution over \(K\). When the exponent is prime,
we denote it by \(q\) to distinguish it from the prime \(p\)
defining the field.

\smallskip\noindent\textbf{Classical cyclotomic theory.}
Over \(\Z\), it suffices to treat exponent \(4\) and the odd prime
exponents, since a solution for \(n\) gives one for each divisor
of \(n\). Fermat's descent treats exponent \(4\)~\cite[Theorem~3.1]{Conrad},
and Euler's treats exponent \(3\)~\cite[Theorem~4]{Salamon}. For a prime
\(q\ge5\), the starting point of the cyclotomic approach is the
factorization
\[
   x^q+y^q=\prod_{j=0}^{q-1}(x+\zeta_q^j y)
   \qquad\text{in }\Z[\zeta_q].
\]
For coprime integers \(x,y\), two distinct factors can share a prime
ideal only above \(q\). If the product is \(z^q\) with \(z\ne0\),
every prime ideal away from \(q\) therefore occurs in each factor
with multiplicity divisible by \(q\).
The passage from ideals to elements is where the class group enters.
If \(q\) does not divide the class number of \(\Q(\zeta_q)\), then
any ideal whose \(q\)-th power is principal is itself principal.
Such primes are called \emph{regular}. Kummer proved Fermat's Last
Theorem for regular primes~\cite{Kummer,Weston}.

When \(q=p\), the factorization takes place in the field in which
we seek solutions. For regular \(p\), Kummer treated pairwise
coprime elements of \(\Z[\zeta_p]\)~\cite[pp.~503--504]{Kol2}, and
Hilbert~\cite[\S172, Satz~168]{Hilbert} removed the coprimality
condition. Kolyvagin~\cite[Theorem~4]{Kol2} extended this result
to fields higher in the cyclotomic tower, in particular to
\(\Q(\zeta_{p^2})\), still with exponent \(p\).

For \(q=p\), the classical approach distinguishes two cases.
Scale the coordinates so that their minimum valuation at
\(1-\zeta_p\) is zero. In the \emph{first case} all three coordinates
are units there. In the \emph{second case} exactly one has positive
valuation. Kolyvagin~\cite[Theorem~4]{Kol1} ruled out the first case when
\(p^2\nmid 2^p-2\). Sweeney~\cite{Sweeney} gave a new sufficient
condition for Kolyvagin's second-case criteria to hold.

For a prime exponent \(q\ge5\) with \(q\ne p\), the factorization
requires the larger field \(K(\zeta_q)=\Q(\zeta_{pq})\).
If \(q\) is inert in \(K\), there is still a unique prime above
\(q\) in \(K\). Kraus~\cite[\S1, Theorem]{Kraus} ruled out the second case at
this prime under the hypothesis that \(q\) does not divide the
class number of \(K(\zeta_q)\). If several primes of \(K\) lie
above \(q\), different coordinates may vanish upon reduction at
different primes. This is one of the difficulties we address here.

\smallskip\noindent\textbf{The modular method.}
Suppose that there is a nontrivial primitive integer solution of
prime exponent \(q\ge5\). After a suitable choice of signs and order
of the terms, Frey's construction~\cite{Frey} gives the semistable
elliptic curve
\[
                 Y^2=X(X-x^q)(X+y^q).
\]
By the work of Wiles~\cite[Theorem~0.4]{Wiles} and Taylor--Wiles~\cite{TW},
every semistable elliptic curve over \(\Q\) is modular.
Ribet's level-lowering theorem~\cite{Ribet}, as predicted by
Serre~\cite[\S4.2]{SerreMod}, then forces the Galois representation on
the \(q\)-torsion of the Frey curve to arise from a cusp form
of weight \(2\) and level \(2\).
Since \(S_2(\Gamma_0(2))=0\), this gives a contradiction.

Over totally real fields, Hilbert modular forms play the role of
classical modular forms. For instance, Kraus~\cite[Corollaire~1]{Kraus5}
treated all prime exponents \(5\le q<10^7\) over
\(\Q(\sqrt5)\), the maximal real subfield of \(\Q(\zeta_5)\).
Freitas, Kraus and Siksek~\cite[Corollary~1.3]{FKS} proved an
effective asymptotic version of Fermat's Last Theorem over the
maximal real subfields of \(\Q(\zeta_{2^r})\) for \(r\ge2\).
A solution over the full cyclotomic field need not be defined over
its real subfield. Section~\ref{sec:dyadic} describes a further
local difficulty at the primes above \(2\).

\smallskip\noindent\textbf{Height bounds and the \(abc\) conjecture.}
The \(abc\) conjecture of Masser and Oesterl\'e illustrates how a
height inequality can bound the exponent in Fermat's equation~\cite[p.~6 of the authors' preprint]{GT}.
Let \(\rad(N)\) denote the product of the distinct prime divisors
of \(N\). A positive power of \(N\) has the same radical as \(N\).
For coprime positive integers satisfying \(a^n+b^n=c^n\), the
\(abc\) inequality gives, for each \(\eps>0\),
\[
 c^n\le C_\eps\,\rad(abc)^{1+\eps}
     \le C_\eps\,c^{3(1+\eps)}.
\]
Since \(c\ge2\) and \(C_\eps\) depends only on \(\eps\), this
bounds \(n\) independently of the solution.
Over a number field, taking \(n\)-th powers multiplies the
logarithmic height by \(n\). The radical counts the primes where
the coordinate valuations take at least two distinct values.
Taking \(n\)-th powers preserves this set.

To compare different fields, one needs to control how the constant
in the height bound depends on the field. Assuming a uniform form
of \(abc\), Kolyvagin and Sweeney~\cite[Corollary~A.10]{Sweeney}
used a lower bound for heights in abelian extensions to rule out
nontrivial solutions for \(q=p\) and all sufficiently large \(p\).
Mok and Zheng~\cite[Theorem~1 and \S2]{MZ1} derived the uniform
number field inequality they needed from OpenAI's separately
formalized Lean theorem \texttt{sharp\_higher\_abc}~\cite{LeanABC}.
Their result implies that for each fixed \(A>0\) and all sufficiently
large primes \(q\), there are no nontrivial solutions of exponent
\(q\) over \(\Q(\zeta_p)\) for any prime \(5\le p\le q^A\).

\smallskip\noindent\textbf{Beal's conjecture and the spectral inequality.}
Beal's conjecture asserts that for all integers \(m,n,r\ge3\), the
equation \(x^m+y^n=z^r\) has no nontrivial primitive solutions in
positive integers \(x,y,z\). A solution is \emph{primitive} if
\(\gcd(x,y,z)=1\).
When the exponents are equal, dividing the bases by their greatest
common divisor turns any solution into a primitive one. Beal's
conjecture therefore implies Fermat's Last Theorem.

OpenAI's Lean proof of Beal's conjecture uses a spectral inequality
as an intermediate theorem~\cite{Lean}. Mok and Zheng~\cite[Corollary~3]{MZ}
applied this inequality to show that any nontrivial solution over
\(\Q(\zeta_p)\) for \(p\ge5\) must have \(n<11\,550+1125\log p\).
This bound settles \(q=p\) for \(p\ge30\,000\). Their finite
verification for the smaller odd primes uses the criteria of
Kolyvagin and Sweeney to handle the irregular primes and completes
the proof for every odd prime \(p\)~\cite[Corollary~11 and Proposition~13]{MZ}.
In this paper we apply the spectral inequality to derive height
estimates and obtain a sharper exponent bound over \(\Q(\zeta_p)\).
For the nine fields in Theorem~\ref{thm:main}, we use local arguments
and descent to handle the remaining prime exponents \(q\ge5\) with \(q\ne p\).

\subsection{Main results}
For each prime \(p\) with \(5\le p\le31\), we rule out nontrivial solutions
over \(\mathbb{Q}(\zeta_p)\) for all integer exponents \(n\ge5\).
For \(p=13\), the same conclusion holds for \(n=3\) and \(n=4\) as well.

\begin{main}\label{thm:main}
Let \(p\) be a prime with \(5\le p\le31\). For every integer \(n\ge5\),
the Fermat equation
\[
                    x^n+y^n=z^n
\]
has no nontrivial solutions over \(\Q(\zeta_p)\).
For \(p=13\), the same conclusion holds for every integer \(n\ge3\).
\end{main}

Among the primes \(5\le p\le31\), the equation \(x^4+y^4=z^4\)
has nontrivial solutions over \(\Q(\zeta_p)\) only for \(p=7\).
Thus the bound \(n\ge5\) in Theorem~\ref{thm:main} is sharp.
In the same range, the equation \(x^3+y^3=z^3\) has nontrivial
solutions over \(\Q(\zeta_p)\) precisely for
                        $ p=5,11,17,19,23,29,31.$
See Section~\ref{sec:low} for details.

\begin{remark}\label{rem:p-three}
We exclude \(p=3\) because the Fermat equation over \(\Q(\zeta_3)\)
has a nontrivial solution for every prime \(q\ge5\).
As observed in \cite[\S6]{MZ}, we may take
\((x,y,z)=(-\zeta_3,-\zeta_3^2,1)\).
Indeed, \(q\) is odd and coprime to \(3\), so raising to the \(q\)-th
power permutes the two primitive cube roots of unity. Hence
\[
 x^q+y^q=-(\zeta_3^q+\zeta_3^{2q})=-(\zeta_3+\zeta_3^2)=1=z^q,
 \qquad xyz=1.
\]
\end{remark}

\begin{remark}\label{rem:classical-flt}
The case \(p=13\) of Theorem~\ref{thm:main} implies Fermat's Last Theorem since \(\Q\subset\Q(\zeta_{13})\).

\noindent Section~\ref{sec:flt} gives a nonmodular proof of Fermat's Last
Theorem over~\(\Q\) that is independent of Section~\ref{sec:low}.
More precisely, we use classical descent for exponents \(3\) and \(4\), Kummer's regular-prime theorem~for
$q=5,7,11,13,17,19,23,29,31,$
and the spectral inequality for every prime \(q\ge37\).
\end{remark}

For any prime \(p\ge5\), we give an explicit upper bound on the exponent
of any nontrivial solution of the Fermat equation over
\(\mathbb{Q}(\zeta_p)\). This bound grows logarithmically with \(p\).

\begin{main}\label{thm:cut}
Let \(p\ge5\) be any prime. For every integer \(m\) satisfying
\[
                      m\ge 1000+141\log p ,
\]
the Fermat equation \(x^m+y^m=z^m\) has no nontrivial solutions
over \(\Q(\zeta_p)\).
\end{main}

All logarithms are natural. Theorem~\ref{thm:cut} includes composite
exponents. For example, over \(\Q(\zeta_{23})\) it applies to every
integer \(m\ge1443\). Theorem~\ref{thm:main} covers every integer
\(m\ge5\) in this field.
For sufficiently large safe primes \(p\), we improve the bound in
Theorem~\ref{thm:cut} for prime exponents from order \(\log p\)
to order \(\log p/\log\log p\).

\begin{main}\label{thm:safe}
For all sufficiently large primes \(p=2r+1\) with \(r\) prime,
and every prime \(q\) satisfying
\[
                         q\ge 68\,\frac{\log p}{\log\log p},
\]
the Fermat equation \(x^q+y^q=z^q\) has no nontrivial solutions
over \(\Q(\zeta_p)\).
\end{main}

Theorem~\ref{thm:safe} does not assume that there are infinitely many
safe primes. Section~\ref{sec:criterion} gives the proof and criteria
for individual pairs \((p,q)\).
For each of the nine primes \(5\le p\le31\), Theorem~\ref{thm:main}
rules out nontrivial solutions over \(\mathbb{Q}(\zeta_p)\) for every
prime exponent \(q\ge5\). For \(p>31\), the bounds in
Theorems~\ref{thm:cut} and~\ref{thm:safe} depend on \(p\).
This leads to the following question.

\begin{openquestion}\label{que:infinite}
Are there infinitely many primes \(p\ge5\) for which the Fermat equation
\(x^q+y^q=z^q\) has no nontrivial solutions over \(\Q(\zeta_p)\)
for every prime exponent \(q\ge5\)?
\end{openquestion}

The following stronger conjecture would give an affirmative answer to
Open Question~\ref{que:infinite}.

\begin{conjecture}\label{conj:all}
For every pair of primes \(p,q\ge5\), the Fermat equation
\[
                       x^q+y^q=z^q
\]
has no nontrivial solutions over \(\Q(\zeta_p)\).
\end{conjecture}

For each fixed prime \(p\ge5\), Theorem~\ref{thm:cut} and the known
case \(q=p\)~\cite[Theorem~1]{MZ} reduce Conjecture~\ref{conj:all}
to the finitely many prime exponents \(5\le q<1000+141\log p\)
with \(q\ne p\).

\subsection{Proof strategy}
Suppose that \(x^m+y^m=z^m\) has a nontrivial solution over \(K\).
Let \(h\) be the height of \((x:y:z)\), which measures the size of the
coordinates up to common scaling. All three proofs compare an upper
bound for \(h\) with a lower bound. The key observation is that, for
fixed \(p\), the upper bound decreases as \(m\) increases.

The triple \((x^m:y^m:z^m)\) has height \(mh\). To compute it, fix one
of the three terms. At each place, take the logarithm of the ratio
of the largest absolute value to that of the chosen term. By the
product formula, the weighted sum of these logarithms is \(mh\).
Complex conjugation lets us choose a term
for which the complex embeddings contribute at most \(2h+\log 2\).
The finite places must therefore contribute at least \((m-2)h-\log 2\).
We use these local estimates in the spectral inequality. When two terms
have equal modulus, we first adjoin a square root, which increases the
field degree by at most a factor of two.

For \(m\ge37\), Proposition~\ref{prop:height} and Lemma~\ref{lem:arch}
give
\[
    0.24<h\le \frac{\tfrac32\log p+10.4}{0.0445m-0.95}.
\]
Once \(m\ge1000+141\log p\), the upper bound is smaller than \(0.24\).
This proves Theorem~\ref{thm:cut}.

\smallskip\noindent\textbf{The nine fields \(\mathbb{Q}(\zeta_p)\) with \(5\le p\le31\).}
To prove Theorem~\ref{thm:main}, we first consider prime exponents
\(q\ge5\). The case \(q=p\) follows from \cite[Theorem~1]{MZ}.
For \(q\ne p\), Theorem~\ref{thm:cut} reduces the problem to \(q<1500\),
leaving \(2124\) pairs \((p,q)\).
For each pair, we reduce \((x:y:-z)\) at every prime above \(q\).
The character calculations in Proposition~\ref{prop:patterns} leave
only two possibilities. Either the same coordinate vanishes at every
such prime, or at each prime the three coordinates are proportional,
in some order, to the three cube roots of unity.

For \(q\ge37\), either pattern forces \(h>22.54\), whereas
Proposition~\ref{prop:height} gives \(h<22.33\). For the \(72\) pairs
with \(q<37\), residue tests exclude the second pattern. We rule out
the first by descent. Starting from a ratio of two coordinates, we
construct a sequence of bounded height whose terms approach \(1\) at
every prime above \(q\) without ever equalling \(1\). The product
formula then forces their heights to grow without bound, a contradiction.

Raising each coordinate to the power \(n/d\) sends a nontrivial
solution for exponent \(n\) to one for any divisor \(d\mid n\).
Every \(n\ge5\) with no prime divisor greater than \(3\) is divisible
by \(6\), \(8\) or \(9\). Section~\ref{sec:low} excludes these three
exponents and, for \(p=13\), also \(3\) and \(4\).
Only this part of the argument uses elliptic-curve modularity and
Kato's theorem~\cite[Corollary~14.3(2)]{Kat}. The deduction over \(\Q\)
in Section~\ref{sec:flt} is independent of both.

\smallskip\noindent\textbf{The fields \(\mathbb{Q}(\zeta_p)\) for safe primes \(p\).}
Suppose \(p=2r+1\) with \(r\) prime. For sufficiently large \(p\),
Theorem~\ref{thm:cut} covers all prime exponents \(q\ge r\).
When \(37\le q<r\), the square of Frobenius fixes the reduction of
the point at every prime above \(q\). Comparing the point with a
suitable Galois conjugate gives the stronger lower bound
\[
    2h+\log 2\ge\log\min\{q,\sqrt p\}.
\]
As \(q\) increases, this lower bound grows until \(q=\sqrt p\) and
then stays constant, while the upper bound continues to decrease.
It therefore suffices to compare the bounds at
\(q=68\log p/\log\log p\). For sufficiently large \(p\) they are
incompatible, proving Theorem~\ref{thm:safe}.

\smallskip\noindent\textbf{External input.}
We use the spectral inequality whose full name in OpenAI's Lean
formalization~\cite{Lean} is
\[
  \text{\ttfamily OAI.NumberTheory.Beal.Spectral.inequality}.
\]
Mok and Zheng~\cite[Theorem~5]{MZ} translate the Lean definitions
into the language of number fields. To apply their formulation,
we construct the auxiliary matrix \(L\) and verify
the required bound for every admissible local map \(D\).
OpenAI~\cite{Lean} notes that the formal proof of Beal's conjecture
differs from the proof in the accompanying paper.
Sutherland~\cite{Replay} reports that the module containing the spectral
inequality passed both the Lean kernel and \texttt{lean4lean} replays.
The proofs and computations in the present paper have not been formalized.

\subsection{A limitation of the modular method at the primes above 2}\label{sec:dyadic}
We explain a local difficulty for a Ribet--Wiles approach. Throughout
this subsection, let \(q\ge5\) be a prime. Put \(K^+=\Q(\zeta_p+\zeta_p^{-1})\) and
\(\theta=\zeta_p+\zeta_p^{-1}\). Both
\(\theta=(1+\zeta_p^2)/\zeta_p\) and
\(1-\theta=-(1+\zeta_p^3)/(\zeta_p(1+\zeta_p))\) are units since
\(\Phi_p(-1)=1\). The residue degree of \(2\) in \(K^+\) is
\(f=\min\{r>0:2^r\equiv\pm1\bmod p\}\).
If \(q\nmid 2^f-1\), then raising to the \(q\)-th power permutes
\(\F_{2^f}^{\times}\). Since \(q\) is odd, Hensel's lemma gives
\(a^q=\theta,\ b^q=1-\theta\)
in each dyadic completion of \(K^+\), hence also over \(K\) locally.
The same global curve
\[
  Y^2=X(X-\theta)(X+1-\theta),\qquad
  \Delta=16\theta^2(1-\theta)^2
\]
is then the Frey curve of a local solution at every prime over \(2\)
and has good reduction away from \(2\). The following table lists
the primes outside this sufficient condition.
\[
\begin{array}{c|rrrrrrrrr}
p&5&7&11&13&17&19&23&29&31\\ \hline
f&2&3&5&6&4&9&11&14&5\\
q\ge5,\ q\mid 2^f-1&\varnothing&7&31&7&5&7,73&23,89&43,127&31
\end{array}
\]
For \(p=7\), the unique prime of \(K^+\) above \(2\) splits into two
primes of \(K\), each with residue field \(\F_8\). The construction
applies at both primes for every prime \(q\ge5\) other than \(7\).

At \(p=5\) one can also identify a curve at the precise level
appearing over \(K^+=\Q(\sqrt5)\). Put \(\eps=(1+\sqrt5)/2\).
The residue field of \(K^+\) above \(2\) is \(\F_4\), so a local
unit \(u\) with \(u^q=\eps\) exists even when \(q=5\).
Since \(\eps-\eps^2=-1\), the local solution \((u,-u^2,-1)\)
has Frey curve
\[
 E_0\colon\quad Y^2=X(X-\eps)(X-\eps^2),\qquad
 \Delta(E_0)=16\eps^6,\qquad j(E_0)=2048 .
\]
Substituting \(X=x+\eps^3,\ Y=y+\eps^3\) gives
\[
 y^2+2\eps^3y=x^3+2\eps^3x^2+2\eps^5x .
\]
Let \(v\) be the valuation at the unique prime \(\mathfrak p=(2)\)
of \(K^+\) above \(2\), normalized by \(v(2)=1\).
The nonzero coefficients \(a_2,a_3,a_4\) have valuation one, so
\(\min_i v(a_i)/i=1/4\). The model is minimal of Kodaira type
\(\mathrm{III}\) by \cite[Theorem~1]{DD}.
Ogg's formula~\cite[Chapter~IV, Formula~11.1]{SilAdv} gives
the conductor exponent \(4+1-2=3\) at \(\mathfrak p\).
This exponent remains \(3\) after base change to \(K\), since
\(K/K^+\) is unramified at \(\mathfrak p\).
Since \(E_0\) has good reduction away from \(2\), the level over
\(K^+\) is \(\mathfrak p^3\). Kraus~\cite[\S7.1]{Kraus5} describes
the unique Hilbert newform of parallel weight two and the unique
isogeny class over \(K^+\) at this level.
Thus the local example realizes that isogeny class.
A comparison at the primes above \(2\) alone cannot exclude this
curve. A modular argument could still use additional information.

\subsection*{Structure of the article}
Section~\ref{sec:prelim} introduces the height notation, Kummer classes,
and Stickelberger character tests. Section~\ref{sec:support} establishes the
spectral height estimate and treats exponents \(3,4,6,8,9\).
Section~\ref{sec:proofs} proves Theorems~\ref{thm:main}, \ref{thm:cut}, and~\ref{thm:safe}
and gives the nonmodular proof of Fermat's Last Theorem over \(\Q\).

\section{Preliminaries}\label{sec:prelim}

\subsection{Heights and local weights}
For a number field \(F\), put \(d_F=[F:\Q]\) and
\(D_F=d_F^{-1}\log|\disc(F)|\). Use absolute values extending the standard
ones on \(\Q\) and write
\[
 n_v=\frac{[F_v:\Q_{v_0}]}{d_F},\qquad \nu_v=-\log|\cdot|_v,\qquad
 h([W])=\sum_v n_v\log\norm{W}_v,\quad
 \norm{W}_v=\max_i |W_i|_v .
\]
Here \(v_0\) is the place below \(v\), and \(h(t)=h(1:t)\).
The local weights over any given place add under extension.
For a finite set \(S\) of finite places put
\(\rad_F(S)=d_F^{-1}\sum_{\q\in S}\log\N\q\).

\subsection{Kummer classes and characters}
Let \(q\ge5\) be a prime different from \(p\).
Take \(N=pq\), \(\eta=\zeta_N\) and \(\zeta=\eta^p\). Put
\[
 L=K(\zeta)=\Q(\eta),\quad
 \Delta=\Gal(L/\Q)=G_q\times G_p,\qquad
 G_d=(\Z/d\Z)^\times\quad(d=q,p).
\]
In the character calculations and in the proof of Theorem~\ref{thm:main},
put \(m=(p-1)/2\) and take \(g\) to be the least positive primitive root modulo \(p\). Let \(s\in G_q\) invert \(\zeta\) and let \(\tau\in G_p\) take \(\zeta_p\)
to \(\zeta_p^g\), each acting trivially on the other factor.
Thus \(c=s\tau^m\) is complex conjugation. Distinguish the two fields
\[
               F=L^{\langle s\rangle},\qquad L^+=L^{\langle c\rangle}.
\]
On \(K\) a bar denotes \(\tau^m\). Its group of roots of unity is
\(\mu_{2p}\). Write \(\sigma_a\in G_q\) for the map \(\zeta\mapsto\zeta^a\)
fixing \(K\).

Write \(E_L=\OO_L^\times\). For nonzero prime ideals \(w\) use integer
valuations. Define two \(\F_q[\Delta]\)-modules
\begin{align*}
 \SSS &=\{[a]\in L^\times/L^{\times q}: w(a)\equiv0\pmod q
                         \text{ for every finite } w\},\\
 \UU &=\{[a]\in\SSS:L(\sqrt[q]{a})/L
                         \text{ is everywhere unramified}\}.
\end{align*}
Taking the ideal with \(q\)-th power \((a)\), and separately using the
unramified Kummer pairing, gives
\begin{equation}\label{eq:kummer}
\begin{gathered}
 0\longrightarrow E_L/E_L^q\longrightarrow\SSS
   \longrightarrow\Cl(L)[q]\longrightarrow0,\\
 \UU\simeq\Hom(\Cl(L)/q\Cl(L),\mu_q).
\end{gathered}
\end{equation}
For the second assertion, the maximal unramified abelian extension of
exponent \(q\) has Galois group \(\Cl(L)/q\Cl(L)\) by the Hilbert class
field theorem. Its Kummer radical is \(\UU\), since an unramified
\(q\)-th root forces the valuation to be divisible by \(q\).
The pairing takes an automorphism and a class to the quotient of the
transformed root by the root, so it is \(\Delta\)-equivariant.

Put \(\mathcal W=\{(11,5),(23,11),(29,7),(31,5)\}\).
For \(5\le p\le31\) these are the pairs with \(q\mid p-1\).
When \(q\nmid p-1\), the order of \(\Delta\) is prime
to \(q\), and we can work in character spaces over \(\Fbar\).
Write \([i,\beta]\) for the character with values \(a^i\) on
\(\sigma_a\) and \(\beta\) on \(\tau\), with
\(i\bmod(q-1)\) and \(\beta^{p-1}=1\).
It is odd if \((-1)^i\beta^m=-1\). Write \(\omega=[1,1]\).
For any unit \(u\), \(u/c(u)\) is a root of unity by Kronecker's theorem.
Thus the only possible odd character of \(E_L/E_L^q\) is \([1,1]\).
For odd \(\chi\ne\omega\), vanishing of \(\Cl(L)[q]_\chi\) implies
\(\SSS_\chi=0\). For any \(\chi\), vanishing of
\((\Cl(L)/q\Cl(L))_{\omega\chi^{-1}}\) implies \(\UU_\chi=0\).

For the nine conductors, the class number \(h_K=\#\Cl(K)\) is
one through \(p=19\) \cite{MM}, and is \(3,8,9\) for \(p=23,29,31\),
respectively \cite[Table~13]{Mu}. Hence \(q\nmid h_K\) for \(q\ge5\)
throughout this range.

Assume \(q\nmid h_K\). Then the \(G_q\)-invariants in \(\SSS\) come from
units of \(K\).
Indeed take the norm and invert \(q-1\) modulo \(q\). The norm has
all valuations divisible by \(q\). Its ideal is a \(q\)-th power,
and its ideal root is principal since \(q\nmid h_K\).
The odd part of these invariants vanishes since \(q\nmid 2p\).
Also the \(G_q\)-invariants of \(\Cl(L)/q\Cl(L)\) vanish by the same
norm. These assertions hold also for \(\mathcal W\).
In the semisimple cases \(\SSS_{[0,1]}=0\) by the norm to \(\Q\).

\subsection{Stickelberger's theorem and the character tests}\label{sec:ch}
Use \(f=pq\), or \(f=q\) when testing \(\beta=1\) in the semisimple case.
On \(\Q(\zeta_f)\) write \(\sigma^{(f)}_a(\zeta_f)=\zeta_f^a\).
For \(b\) prime to \(f\) the integral element
\begin{equation}\label{eq:stick}
 (b-\sigma^{(f)}_b)\frac1f\sum_{a} a\,(\sigma^{(f)}_a)^{-1}
             =\sum_{a}\left\lfloor\frac{ba}{f}\right\rfloor(\sigma^{(f)}_a)^{-1}
\end{equation}
annihilates the ideal class group by Stickelberger's theorem
\cite[Theorem~4.5.6]{Sh}. Both sums run over \(1\le a<f\) with
\((a,f)=1\). To transfer the test to \(L\), take the norm and then extend
ideals. The composite is the sum of the automorphisms over
\(\Q(\zeta_f)\), acting by the relative degree on this character.
This degree is prime to \(q\). The test thus works on both \(q\)-torsion
and reduction modulo \(q\) of the class group of \(L\).

For \(1\le i\le q-2\), take \(b\in\{2,3,5,7,11,13\}\) prime to \(f\).
At \(f=q\) test that some scalar
\(\sum_{a=1}^{q-1}\lfloor ba/q\rfloor a^{-i}\) is nonzero in \(\F_q\).
At \(f=pq\) use
\[
 T_{i,b}(X)=\sum_{(a,pq)=1,\ 1\le a<pq}
       \left\lfloor\frac{ba}{pq}\right\rfloor a^{-i}X^{-\log_g(a\bmod p)}
          \quad\text{in }\F_q[X]/(X^{p-1}-1),
\]
where the exponent is the negative of the index in the cyclic group
generated by \(g\). Thus \(T_{i,b}(\tau)\) annihilates the part
of either class group module with \(G_q\)-character \(\omega^i\).
Write \(H_i\) for the monic gcd of all the \(T_{i,b}\) and the polynomial
\[
 \begin{cases}
 X^m+1 &\text{if \(i\) is even},\\
 (X^m-1)/(X-1)&\text{if \(i\) is odd and \(q\nmid m\)},\\
 X^m-1&\text{if \(i\) is odd and \(q\mid m\)}.
 \end{cases}
\]
Only roots of \(H_i\) can occur as \(\beta\) on the corresponding
odd part with nontrivial \(G_p\)-character. In particular, if \(H_i=1\)
for even \(i\), the whole odd part at \(i\) vanishes. This last statement
uses only B\'ezout's identity, even when \(q\mid m\).

\section{Height estimates and small exponents}\label{sec:support}
We prove the height estimate used in the three main theorems
and classify the small exponents needed for Theorem~\ref{thm:main}.

\subsection{Heights and the archimedean contribution}\label{sec:arch}
We use the height notation of Section~\ref{sec:prelim}, with \(m\) the
exponent, \(p\ge5\) any prime, and \(K=\K\) of degree \(d_K=p-1\).

For \(m\ge2\), let \(C_m\) denote the Fermat curve \(X^m+Y^m=Z^m\)
in \(\PP^2\). Scaling by \(\lambda\in K^\times\) multiplies \(xyz\) by
\(\lambda^3\). Thus \(P=(x:y:z)\in C_m(K)\) is nontrivial precisely when
one (and hence every) representative satisfies \(xyz\ne0\).
For such a point, set \(h=h(P)\) and \(H=mh\).
Permute and change signs of the powered terms so that \(A=B+C\).
At each place define
\[
 M_v=\max(|A|_v,|B|_v,|C|_v),\qquad
 \lambda_T(v)=\log\frac{M_v}{|T|_v},\qquad
 L_T=\sum_{v\nmid\infty}n_v\lambda_T(v)
 \quad (T=A,B,C).
\]
The product formula gives \(\sum_v n_v\lambda_T(v)=H\) for each \(T\).
At a finite place call \(T\) small if \(\lambda_T(v)>0\).
At most one term is small, by the ultrametric inequality. If
\(\q\mid\ell\) has absolute ramification index \(e_\q\) and \(T\) is small,
then \(\lambda_T(\q)\ge m\log\ell/e_\q\), since the discrete valuations
of the terms are multiples of \(m\). Consequently
\begin{equation}\label{eq:rad}
 \rad_K(S_T)\le h,\qquad
 S_T=\{\q:\lambda_T(\q)>0\}.
\end{equation}
Indeed \(n_\q\log\ell/e_\q=\log\N\q/d_K\). This holds separately for
each of the three terms, including primes dividing the conductor.

\begin{lemma}\label{lem:arch}
If \(|A|\ne|C|\) at one complex embedding, then \(L_B\ge H-2h-\log2\).
If \(|A|=|B|\) at one embedding, then \(L_A,L_B\ge H-\log2\).
Moreover \(h>0.24\) in all cases.
\end{lemma}
\begin{proof}
Write \(A/C=\pm t^m\) for a quotient \(t\) of two original coordinates,
and \(u=t\bar t\). Conjugation commutes with all embeddings of \(K\).
Thus \(u\ne1\) in the first case, and \(|t|_v\ne1\) at every infinite
place. For \(b=|t|_v\), the reverse triangle inequality gives
\[
 \frac{|B|_v}{M_v}\ge\frac{|b^m-1|}{2\max(1,b^m)}
               \ge\frac{|1-u|_v}{2\max(1,|u|_v)}.
\]
The sum of \(n_v\log(\max(1,|u|_v)/|1-u|_v)\) over all places is \(h(u)\).
The finite summands are nonnegative. Hence the contribution at infinity
to \(\sum_v n_v\lambda_B(v)\) is at most \(\log2+h(u)\le\log2+2h\),
as in \cite[Lemma 4]{MZ}. In the equality case \(A\bar A=B\bar B\)
holds in \(K\), so \(M_v\le2|A|_v=2|B|_v\) at every infinite place.

Some pair has different moduli. Otherwise \(|B/C|=|1+B/C|=1\) would
put a primitive cube root of unity in \(K\), which is unramified at \(3\).
For such a pair \(u=t\bar t\) is totally positive and different from one.
Set \(g=(1+\sqrt5)/2\), \(\beta=1/(1+g^2)\). Differentiation on \((0,1)\)
and inversion give
\[
 \frac{w^\beta|1-w|^{1-2\beta}}{\max(1,w)}
                   \le g^{-1}\qquad(w>0),
\]
with equality at \(g^{\pm2}\). At finite places the corresponding quotient
of absolute values is at most one. Multiplication with the weights \(n_v\)
and the product formula give \(2h\ge h(u)\ge\log g>0.48\).
\end{proof}

\subsection{The spectral input}\label{sec:spectral}
We give the exact specialization needed from \cite[Theorem 5]{MZ},
following their proof of Proposition~7 up to the estimation of the local
integral. Let \(F\) be totally imaginary, \(d=d_F\), and
\(Q=[W]\in\PP^1(F)\) distinct from the three directions
\[
                  \A=\{(1,0),(0,1),(1,-1)\}.
\]
At each finite \(v\mid\ell\) choose \(\alpha_v\in\A\) and
\begin{equation}\label{eq:choice}
 0\le c_v\le\log\frac{\norm{W}_v}{|\det(\alpha_v,W)|_v}.
\end{equation}
The \(c_v\) have finite support. Write \(e_v,b_v\) for the absolute
ramification index and the exponent of the absolute different in the
discrete valuation. Put
\[
 \mathcal C=\sum_{v\nmid\infty} n_v c_v,\qquad
 w_v=2c_v/3,\qquad
 \eps_v=\frac{b_v+\mathbf1_{\{c_v>0\}}}{e_v}\log\ell ,
\]
and define the integral
\[
 \psi_v=\int_1^2\min\{tw_v,\,2c_v-tw_v,\,c_v-\eps_v\}\frac{dt}{t^2}.
\]
\begin{lemma}\label{lem:spec}
Assume that
\begin{equation}\label{eq:stab}
                 \mathcal C>2h(Q)+2\log2+3/2 .
\end{equation}
Then
\begin{equation}\label{eq:spec}
 \sum_{v\nmid\infty}n_v(\psi_v-0.073w_v)
        \le h(Q)+\tfrac12 D_F+\tfrac12\log d+7 .
\end{equation}
\end{lemma}
\begin{proof}
Pass to the Galois closure \(E/\Q\) of \(F\), pulling each choice up to all
places above it. The weighted sums do not change. For any fixed
\(\alpha\in\A\), the product formula on \(\det(\alpha,W)\) gives
\(\sum_{\alpha_v=\alpha}n_v c_v\le h(Q)+\log2\), since the finite
proximities are nonnegative and those at infinity are at least \(-\log2\).
A nonzero vector lies on at most one of the three lines. The stability
expression in \cite[(6)]{MZ} is consequently at least
\((\mathcal C-2h(Q)-2\log2)/3>1/2\), uniformly in that vector.

At \(c_v>0\) complete \(\alpha_v\) to an integral basis of determinant
one with second row \(\beta_v\). After local normalization to maximum
norm one the first determinant in \eqref{eq:choice} has absolute value
less than one, so \(\det(W,\beta_v)\) is a unit in that normalization.
At zero weight, change the basis to put a coordinate of maximal absolute
value in the denominator. The slope
\(s_v=\det(\alpha_v,W)/\det(W,\beta_v)\) thus has \(\nu_v(s_v)\ge c_v\).
It belongs to \(F\) and is unchanged by scaling \(W\).

Fix an embedding into \(\overline{\Q}_\ell\) inducing the chosen place.
Following \cite[\S3.1, (4)]{MZ}, a \emph{jet} is any map
\(D:\overline{\Q}_\ell\to\mathbb C_\ell\) satisfying
\[
\begin{aligned}
 |D(u+z)-D(u)-D(z)|_\ell&\le\max\{|u|_\ell,|z|_\ell\},\\
 |D(uz)-uD(z)-zD(u)|_\ell&\le |u|_\ell |z|_\ell
\end{aligned}
\]
for all \(u,z\in\overline{\Q}_\ell\). In \cite[\S3.1, (5)]{MZ} we take
\(d_v=c_v-\eps_v\). The bound \(\nu_v(Ds_v)\ge d_v\) must hold for
every such \(D\). This follows from \cite[Lemma~6]{MZ}.
Use the bound with \(b_v+1\) at positive weight and the one with \(b_v\)
at zero weight. The different is that of \(F\) because the slope belongs
to \(F\), even after the data have been pulled up to \(E\).
This verifies the local hypotheses, including places of zero weight with
a negative derivative bound.

For completeness, the two jet bounds follow by reducing the restriction
of \(D\) to the local ring of \(F\) modulo the valuation ring of
\(\mathbb C_\ell\). The two jet inequalities make this reduction a
\(\Z\)-derivation into the quotient of \(\mathbb C_\ell\) by its valuation
ring. The different annihilates the module of relative differentials
\cite[Ch.~III]{Serre}, giving \(\nu_v(Ds)\ge-(b_v/e_v)\log\ell\)
for integral \(s\). For \(s=\varpi^j u\ne0\) with \(u\) a unit, the product
inequality gives \(Ds/s\equiv jD\varpi/\varpi+Du/u\) modulo that valuation
ring. Applying the first bound to \(\varpi,u\) gives the second bound
\(\nu_v(Ds)\ge\nu_v(s)-(b_v+1)\log\ell/e_v\).

To check the constants, let \(\mathfrak a=W_1\OO_F+W_2\OO_F\).
Minkowski's theorem applied to \(\mathfrak a^{-1}\) yields an integral
representative \(X\) with
\(\norm{\sigma X}_\infty\le R=2\exp(h(Q)+D_F/2)\) for every embedding.
Indeed, the product of discs of radii \(R/\norm{\sigma W}_\infty\),
one for each conjugate pair, has volume
\(\pi^{d/2}2^d\sqrt{|\disc F|}/\N\mathfrak a\).
The covolume is \(2^{-d/2}\sqrt{|\disc F|}/\N\mathfrak a\).

Take the matrix \(L\) with the \(d\) conjugates of \(X\) as rows, followed
by \(N(1,0),N(0,1),N(1,-1)\) and two zero rows,
\(N=\lceil64\sqrt d\,R\rceil\). Each automorphism of \(E\) selects the
row associated to its restriction to \(F\). These selections may repeat.
With \(G=\left(\begin{smallmatrix}2&-1\\-1&2\end{smallmatrix}\right)\)
and \(\eta=1/1024\), at each embedding of \(E\) we have
\[
 N^2G\le\Xi_\sigma=I+\sigma(L)^*\sigma(L)
      \le N^2G+(1+2dR^2)I\le(1+\eta)N^2G .
\]
For each \(\alpha\in\A\), \(\alpha G^{-1}\alpha^{\mathsf t}=2/3\).
Write \(\operatorname{av}_\sigma\) for the uniform average over the complex
embeddings of \(E\). The terms of \cite[(7)]{MZ} are
\[
 J=\operatorname{av}_\sigma\tfrac12\log\det\Xi_\sigma,\qquad
 S_v=\operatorname{av}_\sigma\left(
 \tfrac14\log\det\Xi_\sigma+
 \tfrac12\log(\alpha_v\Xi_\sigma^{-1}\alpha_v^{\mathsf t})\right).
\]
Using the upper bound for the determinant and the lower bound for the
matrix in the inverse term gives
\begin{align*}
 S_v&\le\tfrac14\log(4/3)+\tfrac12\log(1+\eta)<0.073
       \qquad(c_v>0),\\
 \tfrac12 J+\log2
 &\le\log N+\tfrac14\log3+\tfrac12\log(1+\eta)+\log2
 \le h(Q)+\tfrac12D_F+\tfrac12\log d+7,
\end{align*}
where \(N\le65\sqrt d\,R\). The powers of \(N\) cancel in \(S_v\).
Now \cite[Theorem 5]{MZ} bounds the sum of
\(n_v(\psi_v+\delta_v-w_v S_v)\) by \(J/2+\log2+2\theta\).
Since \(\delta_v=-\log\norm X_v\ge0\) and
\(2\theta=-\gamma-\log(2\pi)+2\log2<0\), we obtain \eqref{eq:spec}.
\end{proof}

\subsection{The local loss and ramification}\label{sec:loss}
The purpose of retaining \(\psi_v\) is to bound the loss at primes where
the approximation is strong. With \(c=c_v,\ \eps=\eps_v\), write
\[
 \mathcal L_v=\int_1^2
       \left(\eps-\frac{2c}{3}|t-3/2|\right)_+\,\frac{dt}{t^2},
 \qquad s_+=\max(s,0).
\]
The two affine functions in \(\psi_v\) meet at \(3/2\) with value \(c\).
Splitting the integral there gives
\begin{equation}\label{eq:gain}
 \psi_v-0.073w_v
 =\left(\frac13+\frac23\big(\log(9/8)-0.073\big)\right)c-\mathcal L_v
 \ \ge\ 0.363c-\mathcal L_v .
\end{equation}
The numerical inequality follows already from
\(\log(9/8)\ge1/8-1/128+1/1536-1/16384\).
We have \(\mathcal L_v\le\eps/2\), with equality when \(c=0\).
If \(c>0\), majorizing \(1/t^2\) by one and integrating over the entire
triangle gives the second bound
\begin{equation}\label{eq:triangle}
                  \mathcal L_v\le \frac{3\eps^2}{2c}.
\end{equation}
For fixed \(\eps\) this bound decreases as \(c\) increases.

The discriminant satisfies \(D_F=\sum_{v\nmid\infty} n_v(b_v/e_v)\log\ell\).
By \eqref{eq:spec} and \eqref{eq:gain}, under \eqref{eq:stab} we obtain
\begin{equation}\label{eq:cost}
 0.363\mathcal C\le h(Q)+\tfrac12\log d_F+7+
 \sum_{v\nmid\infty} n_v E_v,\qquad
 E_v=\frac{b_v}{2e_v}\log\ell+\mathcal L_v .
\end{equation}
In particular, at a ramified place with \(c_v=0\), the cost \(E_v\)
is the \emph{full} local different contribution.

\begin{remark}
The refinement in \eqref{eq:triangle} is essential to the constants used
here. At a tame place with \(c_v\ge (m/2)\log\ell\) the loss is at
most \((3/m)\log\ell\). The bound \(\eps_v/2\) alone gives
\((\log\ell)/2\), independently of \(m\). This difference is material
when \(m=37\).
\end{remark}

\begin{lemma}\label{lem:cost}
Suppose \(F=K\) or \(F/K\) is quadratic. For the quantities above,
\[
 \sum_{v\mid p}n_vE_v\le\log p,\qquad
 \sum_{v\mid2}n_vE_v\le
 \begin{cases}
 \frac12\log2& (F=K),\\
 2\log2& ([F:K]=2).
 \end{cases}
\]
At \(v\mid\ell\) with \(\ell\ne2,p\), we have \(E_v\le\tfrac12\log\ell\)
if \(c_v=0\), and this cost is zero if also \(e_v=1\).
Still assuming \(\ell\ne2,p\), when \(c_v\ge(m/2)\log\ell\), \(m\ge37\), we have
\[
 E_v\le
 \begin{cases}
 0.10\log\ell& (e_v=1),\\
 0.35\log\ell& (e_v=2).
 \end{cases}
\]
\end{lemma}
\begin{proof}
At any prime the crude loss bound gives
\(E_v\le (b_v/e_v+1/(2e_v))\log\ell\).
At \(p\) the absolute ramification index is \(p-1\) or \(2(p-1)\).
Both are tame, so \(b_v=e_v-1\) and
\(b_v/e_v+1/(2e_v)=1-1/(2e_v)<1\).
The base is unramified at \(2\). A ramified quadratic extension there has
different exponent at most three. Indeed a uniformizer has Eisenstein
polynomial \(T^2+aT+b\). At the uniformizer the two derivative terms
have respective valuations \(3\) and an even integer or infinity.
Thus \(E_v\le(3/2+1/4)\log2\) in the ramified case.
In the unramified case \(E_v\le\frac12\log2\).
The weights above each rational prime sum to one.

Elsewhere \(b_v=e_v-1\) and \(e_v\le2\). For \(c_v=0\) this proves the
assertion by the formula after \eqref{eq:cost}. For \(c_v>0\) we have
\(\eps_v=\log\ell\). Under the stated lower bound on \(c_v\),
\eqref{eq:triangle} gives \(\mathcal L_v\le(3/m)\log\ell<0.10\log\ell\).
The first term of \(E_v\) adds at most \(\tfrac14\log\ell\).
\end{proof}

\subsection{The spectral height estimate}\label{sec:covers}
For \(K=\Q(\zeta_p)\), Mok and Zheng~\cite[Corollary~3]{MZ} exclude
nontrivial solutions for \(m\ge11550+1125\log p\). The following
estimate, combined with Lemma~\ref{lem:arch}, lowers this threshold
to \(1000+141\log p\) in Theorem~\ref{thm:cut}.

\begin{proposition}\label{prop:height}
For every prime \(p\ge5\), \(K=\Q(\zeta_p)\), \(m\ge37\) and \(P\in C_m(K)\) nontrivial, one has
\begin{equation}\label{eq:main}
              (0.0445m-0.95)h(P)\le\tfrac32\log p+10.4 .
\end{equation}
\end{proposition}

\begin{proof}
Put \(h=h(P)\) and \(H=mh\), and use the notation of Section~\ref{sec:arch}.
If \(H\le30\), the left side of \eqref{eq:main}
is at most \(0.0445H\le1.335\). Suppose henceforth \(H>30\).
For a prime \(\q\) of \(K\) over \(\ell\ne2,p\), the base is unramified,
and
\begin{equation}\label{eq:transfer}
            \sum_{v\mid\q} n_v\log\ell=\frac{\log\N\q}{[K:\Q]}.
\end{equation}
This identity allows us to apply \eqref{eq:rad} even if a prime ramifies
in the auxiliary quadratic extension.

\subsubsection*{Case 1. The three moduli are pairwise distinct}
Use \(F=K\), \(Q=(x^m:y^m)\), so \(h(Q)\le H\).
The three determinants are \(y^m,-x^m,z^m\). At every finite place
\(\max(|x^m|_v,|y^m|_v)=M_v\).
Choose the row corresponding to the small term with \(c_v=\lambda_T(v)\),
and \(c_v=0\) when there is no small term. The point avoids the three
directions since \(xyz\ne0\). Applying Lemma~\ref{lem:arch} three times gives
\[
                \mathcal C\ge3H-6h-3\log2 .
\]
This implies \eqref{eq:stab} since
\((1-6/37)30>5\log2+3/2\).

Away from \(2,p\), positive \(c_v\) are at least \(m\log\ell\).
Lemma~\ref{lem:cost} and \eqref{eq:rad} give total cost at most
\(3(0.10)h\) there. Using \(d_K=p-1<p\) in \eqref{eq:cost} gives
\[
 0.363(3H-6h-3\log2)
    \le H+\tfrac32\log p+7+\tfrac12\log2+0.30h .
\]
Consequently
\begin{equation}\label{eq:case1}
            (0.089m-2.478)h\le\tfrac32\log p+9 .
\end{equation}

\subsubsection*{Case 2. Two moduli agree}
Choose \(A=B+C\) with \(|A|=|B|\) at one, hence every, infinite place.
Set
\[
           R^2=-B/C,\qquad F=K(R),\qquad Q=(1-R:2R).
\]
The field \(F\) is totally imaginary since it contains \(K\).
We have \([F:K]\le2\), and \(R\notin\{0,1,-1\}\) as \(ABC\ne0\).
Thus \(Q\) avoids \(\A\), with determinants \(2R,\ R-1,\ 1+R\).
The coordinate change has norm at most two at infinity and at most one
elsewhere, so
\[
            h(Q)\le h(R)+\log2
                  =\tfrac12 h(B:C)+\log2\le\tfrac12 H+\log2.
\]
We describe the choices in \eqref{eq:choice} at each finite place of \(F\).
\begin{itemize}
\item If \(B\) is small, then \(|R|_v<1\), so \(\norm{(1-R,2R)}_v=1\).
The determinant \(2R\) allows \(c_v=\lambda_B(v)/2\).
\item If \(A\) is small, then \(|R|_v=1\) and
\((1-R)(1+R)=A/C\). The smaller valuation of \(1-R,1+R\) is at most
\(\nu_v(2)\) since their sum is \(2\). The norm of the representative is
at least \(|2|_v\). Choosing the better of the remaining two determinants
therefore permits \(c_v=(\lambda_A(v)-2\nu_v(2))_+\).
\item In all other cases set \(c_v=0\). This includes every prime at
which \(C\) is small.
\end{itemize}
By Lemma~\ref{lem:arch},
\[
 \mathcal C\ge L_A+\tfrac12 L_B-2\log2
        \ge\tfrac32 H-\tfrac72\log2 .
\]
This implies \eqref{eq:stab}, since \(H/2>(15/2)\log2+3/2\).

At primes outside \(2,p\), adjoining the square root of a unit is
unramified. This applies if \(A\) is small or no term is small.
Away from \(2,p\), if \(A\) or \(B\) is small then \(c_v\ge(m/2)\log\ell\).
By Lemma~\ref{lem:cost}, the respective upper bounds on \(E_v/\log\ell\)
for \(A,B,C\) small are \(0.10,0.35,0.50\), and the cost is zero when
no term is small. Summing by \eqref{eq:rad} and \eqref{eq:transfer} gives
\(0.95h\). As \(d_F\le2d_K<2p\), \eqref{eq:cost} yields
\[
 0.363\left(\tfrac32H-\tfrac72\log2\right)
 \le \tfrac12H+\tfrac32\log p+7+\tfrac72\log2+0.95h .
\]
It follows that
\begin{equation}\label{eq:case2}
                 (0.0445m-0.95)h\le\tfrac32\log p+10.4 ,
\end{equation}
since \(7+4.7705\log2<10.4\).

For \(m\ge37\), we have \(0.089m-2.478\ge0.0445m-0.95\), since
\(0.0445m\ge1.6465>1.528\). Both \eqref{eq:case1} and \eqref{eq:case2}
therefore imply \eqref{eq:main}.
\end{proof}

\subsection{The exponents 3, 4, 6, 8 and 9}\label{sec:low}
Let \(\mathcal P=\{5,7,11,13,17,19,23,29,31\}\). For \(p\in\mathcal P\), put
\(K_p=\Q(\zeta_p)\) and let \(K_{p,d}\) be its unique subfield of degree
\(d\mid p-1\). In particular \(F_p=K_{p,2}=\Q(\sqrt{D_p})\), where
\(D_p=(-1)^{(p-1)/2}p\). In this subsection \(F_p\) denotes a number field and
\(\F_p\) denotes a finite field. Let \(C_n\) be the plane curve \(x^n+y^n=z^n\).

For instance, \(\Q(\zeta_5)\) contains the following nontrivial cubic point.
\[
               (9+\sqrt5)^3+(9-\sqrt5)^3=12^3 .
\]

\begin{proposition}\label{prop:low}
For \(p\in\mathcal P\), the conductors for which \(C_n(K_p)\) contains
a point with \(xyz\ne0\) are exactly the following.
\[
\begin{array}{c|l}
 n & \text{Conductors admitting a nontrivial point}\\ \hline
 3 & 5,11,17,19,23,29,31\\
 4 & 7\\
 6,8,9 & \varnothing
\end{array}
\]
\end{proposition}

We first bound the fields of definition of certain elliptic curve points.
This part of the argument uses modularity over \(\Q\) and Kato's theorem.
For the subsequent descent we use Aigner's classification over quadratic
fields \cite{Aig4,Aig69}, as recorded in \cite[Section~5]{JM}.

\subsubsection{Elliptic curves and fields of definition}
Consider the following elliptic curves over \(\Q\), indexed by their conductors.
\[
\begin{array}{ccl}
N&\text{LMFDB label}& E_N\\ \hline
27 & 27.\mathrm{a}3 & Y^2=X^3-432\\
32 & 32.\mathrm{a}4 & Y^2=X^3+4X\\
36 & 36.\mathrm{a}4 & Y^2=X^3+1\\
64 & 64.\mathrm{a}3 & Y^2=X^3-4X
\end{array}
\]
For \(N=27\) the substitution \(X=4u,\ Y=8v+4\) gives
\(v^2+v=u^3-7\). These models identify the conductors in \cite{ECdata}.
All four curves have good reduction at every \(p\in\mathcal P\).

\begin{lemma}\label{lem:lowdesc}
Let \(d\mid p-1\). Suppose that \(L(E_N,\chi,1)\ne0\) for each character of
\(G=\Gal(K_p/\Q)\) whose order does not divide \(d\). Then
\[
                         E_N(K_p)=E_N(K_{p,d}).
\]
More generally, when \(d\mid b\mid p-1\), it suffices to test characters
whose order divides \(b\) and does not divide \(d\) to conclude
\(E_N(K_{p,b})=E_N(K_{p,d})\).
\end{lemma}

\begin{proof}
By modularity \(E_N\) is a quotient of \(J_1(N)\) over \(\Q\).
Kato's Corollary~14.3(2) \cite{Kat} gives finiteness of the
\(\chi\)-part of \(E_N(K_p)\) whenever the stated central value is nonzero.
Thus that character is absent from \(E_N(K_p)\otimes_\Z\mathbb C\).
The characters occurring on \(E_N(K_{p,b})\otimes_\Z\mathbb C\) have
orders dividing \(b\). Under the indicated tests their orders all divide
\(d\). Consequently \(\sigma P-P\) is torsion for every \(P\in E_N(K_{p,b})\)
and \(\sigma\in\Gal(K_p/K_{p,d})\).

Total ramification at \(p\) implies that \(P\) and \(\sigma P\) have
the same reduction. Good reduction therefore makes their difference
a point of \(p\)-power order. To exclude torsion of order \(p\), take a prime
\(\ell>3\) with \(\ell\equiv1\bmod p\) and \(\ell\equiv-1\bmod 12\),
using Dirichlet's theorem. It splits completely in \(K_p\).
For \(N=27,36\), cubing permutes \(\F_\ell\), giving
\(\#E_N(\F_\ell)=\ell+1\). For \(N=32,64\), the terms for \(X\) and
\(-X\) in the quadratic character sum cancel since \(-1\) is a nonsquare.
Again the order is \(\ell+1\), congruent to \(2\bmod p\).
Reduction at \(\ell\) is injective on \(p\)-torsion, so \(\sigma P=P\).
\end{proof}

\subsubsection{The central values}
Set \(S=\{7,17,29\}\) and
\[
 d_p=
 \begin{cases}
 1 & p=7,13,\\
 3 & p=19,\\
 2 & \text{otherwise}.
 \end{cases}
\]
For a character of order \(e\) the following table lists all tests used.
The last two columns give the number of individual characters tested
over all indicated conductors and a strict lower bound for
\(|L(E_N,\chi,1)|\) in that row.
\begin{equation}\label{eq:lowtable}
\begin{array}{cclrr}
 N&p&\text{Condition on }e&\text{Count}&\text{Bound}\\ \hline
 27 & \mathcal P & e\nmid d_p &129&0.092\\
 32 & \mathcal P\setminus S & e>2 &84&0.121\\
 32 & S & e=4 &4&2.065\\
 36 & \mathcal P & e>2 &128&0.083\\
 64 & S & e>2 &44&0.097
\end{array}
\end{equation}
The computation makes
no assumption about the vanishing or nonvanishing of the remaining twists.

Here are the formulas and error bounds for the certificate.
Write \(f(z)=\sum_{m\ge1}a_m e^{2\pi i m z}\) for the normalized newform
of \(E_N\). At good primes use
\(a_\ell=\ell+1-\#E_N(\F_\ell)\) and
\(a_{\ell^j}=a_\ell a_{\ell^{j-1}}-\ell a_{\ell^{j-2}}\) for \(j\ge2\).
At the additive primes dividing \(N\), set \(a_{\ell^j}=0\) for \(j\ge1\).
Use multiplicativity on coprime factors. For \(E_{27}\) at \(2\) the
smooth model above gives \(a_2=0\).

For all four curves \(a_2=a_3=0\) and \(|a_m|\le m\).
Indeed at good primes \(\ell\ge5\) the Hasse bound and the recursion give
\(|a_{\ell^j}|\le(j+1)\ell^{j/2}\le\ell^j\), and at \(2,3\) the recursion
gives the bound directly. In the weight-two slash convention we have
\(f|W_N=-f\), where \(W_M=\left(\begin{smallmatrix}0&-1\\M&0\end{smallmatrix}\right)\).
To check the sign, put \(r_0=\exp(-2\pi/\sqrt N)<0.46\).
Then \(f(i/\sqrt N)\) is nonzero since
\(\sum_{m\ge4}m r_0^m=r_0^4(4-3r_0)/(1-r_0)^2<r_0\).
Evaluating the Fricke eigenvalue at its fixed point gives \(-1\).

Each tested character is nonprincipal modulo the prime \(p\), hence
primitive. Put
\[
 r=\exp(-2\pi/(p\sqrt N)),\quad
 T_\chi=\sum_{m\ge1}\frac{a_m\chi(m)}m r^m,\quad
 \tau(\chi)=\sum_{u=1}^{p-1}\chi(u)e^{2\pi i u/p}.
\]
Then
\begin{equation}\label{eq:lowL}
 L(E_N,\chi,1)=T_\chi+\chi(N)\frac{\tau(\chi)^2}{p}\overline{T_\chi}.
\end{equation}
For clarity, write \(A_u=\left(\begin{smallmatrix}1&u/p\\0&1\end{smallmatrix}\right)\)
and choose \(v\equiv-(Nu)^{-1}\pmod p\) for \(p\nmid u\). The identity
\[
 A_u W_{Np^2}
 =p\begin{pmatrix}(1+uNv)/p&u\\Nv&p\end{pmatrix} W_N A_v
\]
has middle matrix in \(\Gamma_0(N)\). Applying it to
\(f_\chi=\tau(\bar\chi)^{-1}\sum_{u=1}^{p-1}\bar\chi(u) f|A_u\)
and using \(\tau(\chi)\tau(\bar\chi)=\chi(-1)p\) gives
\(f_\chi|W_{Np^2}=-\chi(N)\tau(\chi)^2 f_{\bar\chi}/p\).
Split \(2\pi\int_0^\infty f_\chi(it)\,dt\) at \(1/(p\sqrt N)\)
and substitute \(t=1/(Np^2s)\) in the lower integral to obtain
\eqref{eq:lowL}.

\subsubsection{Reproducible bounds}
The script \verb|verify_small_exponents.py| described in
Section~\ref{sec:verification} computes the bounds in \eqref{eq:lowtable}
using only integer and rational arithmetic. For a generator \(g\bmod p\),
it takes \(\chi_j(g)=\exp(2\pi i j/(p-1))\) for \(1\le j<p-1\),
testing the order \(e=(p-1)/\gcd(p-1,j)\). It sums through \(m=1500\).
Since \(r<0.976\) and \(|\tau(\chi)|=\sqrt p\), the combined truncation
error is bounded by
\[
                \frac{2(0.976)^{1501}}{1-0.976}<2\cdot10^{-14}.
\]
All real intervals are rounded outwards to multiples of \(10^{-36}\).
The program encloses \(\pi\) by Machin's formula with alternating
arctangent sums and \(\sqrt N\) by an integer square root after scaling.
Taylor polynomials through degree \(100\) for \(e^{-t},\sin t,\cos t\)
on \(0\le t\le7\) have error at most \(7^{101}/101!<10^{-36}\).
The distance from zero to the resulting complex rectangle, rounded
down and reduced by the tail bound, gives the certified lower bound.

\subsubsection{The cubic}
The curve \(C_3\), with origin \((1:-1:0)\), is isomorphic to \(E_{27}\).
On \(x^3+y^3=1\) the maps in the two directions are
\[
 X=\frac{12}{x+y},\qquad Y=\frac{36(x-y)}{x+y},
 \qquad x=\frac{36+Y}{6X},\qquad y=\frac{36-Y}{6X}.
\]
These inverse rational maps extend to the smooth projective curves.
Lemma~\ref{lem:lowdesc} and \eqref{eq:lowtable} therefore give
\begin{equation}\label{eq:lowcubic}
             C_3(K_p)=C_3(K_{p,d_p}).
\end{equation}
For \(p=7,13\) the right side is \(C_3(\Q)\), which consists of the three
trivial rational points by Fermat's theorem for exponent three.

For six of the other conductors take
\((x:y:z)=(a+b\sqrt{D_p}:a-b\sqrt{D_p}:c)\) with the following values.
\[
\begin{array}{c|rrrrrr}
 p&5&11&17&23&29&31\\ \hline
 a&9&-1&36&9&243&-9\\
 b&1&1&127&1&7295&197\\
 c&12&4&390&6&13104&402
\end{array}
\]
In each column \(2a^3+6D_pab^2=c^3\) and \(c(a^2-D_pb^2)\ne0\).

For \(p=19\), set
\(t=\sum_{j\in\{1,7,8,11,12,18\}}\zeta_{19}^{\,j}\).
Expansion gives \(t^3+t^2-6t-7=0\), an irreducible equation by the
rational root test. Take
\[
 \begin{aligned}
 x&=690+526t-59t^2,\\
 y&=390-238t-301t^2,\\
 z&=630-84t-336t^2.
 \end{aligned}
\]
All three coordinates are nonzero. Reduction by the cubic polynomial gives
\[
 x^3+y^3=z^3=-251973288-746066160t-433562976t^2 .
\]
The certificate verifies this identity directly in the cyclotomic field.

\subsubsection{The quartic and the eighth powers}
Normalize a nontrivial quartic point by \(z=1\). For
\(v^2=1+\epsilon u^4\), \(\epsilon=\pm1\) and \(u\ne0\), put
\[
        X=\frac{2(1+v)}{u^2},\qquad Y=\frac{2X}{u}.
\]
Then \(Y^2=X^3-4\epsilon X\), and \(X,Y\ne0\) since \(v=-1\)
would give \(u=0\). The inverse is \(u=2X/Y,\ v=Xu^2/2-1\).
We apply this to
\[
\begin{array}{ccl}
 \epsilon=-1 &(u,v)=(x,y^2),\ (y,x^2) &\text{on the model for }E_{32},\\
 \epsilon=+1 &(u,v)=(x/y,1/y^2)        &\text{on the model for }E_{64}.
\end{array}
\]
If \(p\notin S\), Lemma~\ref{lem:lowdesc} for \(E_{32}\) gives
\(x,y\in F_p\). For \(p\in S\), first use \(E_{64}\) to obtain
\(x/y,1/y^2\in F_p\). Thus \(F_p(x,y)=F_p(y)\) has degree at most two
over \(F_p\). For \(p=7\) the extension \(K_p/F_p\) has odd degree,
so \(x,y\in F_p\). For \(p=17,29\) the coordinates lie in \(K_{p,4}\).
The order-four tests for \(E_{32}\), applied with \(b=4,d=2\),
now give \(x,y\in F_p\) in these two cases as well.

Aigner's quartic classification \cite{Aig4,JM} leaves precisely
\(p=7\), with coordinates, up to independent signs and interchange,
\[
                    x=\frac{1+\sqrt{-7}}2,\qquad
                    y=\frac{1-\sqrt{-7}}2.
\]
Indeed \(x+y=1,\ xy=2\), so \(x^4+y^4=1\).
Every listed coordinate, including either sign, has norm \(2\) from
\(F_7\) and norm \(2^3=8\) from \(K_7\) to \(\Q\). A square in \(K_7\)
has square norm. Thus these points cannot arise by squaring the
coordinates of a normalized eighth-power solution. This excludes
exponent eight throughout \(\mathcal P\).

\subsubsection{The sixth powers}
For \(x^6+y^6=1\) with \(xy\ne0\), both
\[
                   (-x^2,y^3),\qquad(-y^2,x^3)
\]
belong to \(E_{36}(K_p)=E_{36}(F_p)\) by Lemma~\ref{lem:lowdesc}
and \eqref{eq:lowtable}. Division of the cubes by the squares gives
\(x,y\in F_p\). Aigner's theorem for exponent six over quadratic fields
\cite{Aig69,JM} excludes such a point.

\subsubsection{The ninth powers}
If \(x^9+y^9=1\), then \((x^3,y^3)\) lies on \(C_3\).
By \eqref{eq:lowcubic} both cubes belong to \(K_{p,d_p}\).
Since \(K_p\) is unramified at \(3\), it contains no nontrivial cube
root of unity. An automorphism of \(K_p\) fixing a cube therefore fixes
its cube root in \(K_p\). Thus \(x,y\in K_{p,d_p}\). For \(p\ne19\)
we are done by Aigner's theorem for exponent nine over quadratic fields
\cite{Aig69,JM}, which includes rational points.

It remains to consider \(p=19\) and the cyclic cubic field \(L=K_{19,3}\).
Suppose \(xy\ne0\) and write
\[
        U=x^3,\qquad V=y^3,\qquad P=(U:V:1)\in C_3(L).
\]
The point \(P\) has three distinct conjugates, since a nontrivial rational
point on \(C_3\) is impossible.

\emph{The trace is zero.}
There is a unique place of \(L\) over \(19\), totally ramified with
residue field \(\F_{19}\). Reduce \((x:y:1)\) projectively after local
normalization, allowing the last coordinate to vanish on reduction.
The ninth powers in \(\F_{19}\) are \(0,1,-1\). Three nonzero such
values cannot satisfy the Fermat equation. Hence the reduction has
a zero coordinate, and the same is true of its coordinatewise cube \(P\).

On the smooth plane cubic modulo \(19\), every point with a zero
coordinate is a flex. Indeed, substituting its tangent line leaves a
nonzero multiple of the cube of that coordinate. With the rational flex
\(O=(1:-1:0)\) as origin, the reduction of \(P\) is therefore killed by
three. If \(\sigma\) generates \(\Gal(L/\Q)\), all three conjugates
have the same reduction. Good reduction gives
\[
            P+\sigma P+\sigma^2P\equiv O\pmod{\mathfrak p_{19}}.
\]
This sum belongs to \(C_3(\Q)\). Its three possible values
\(O,(1:0:1),(0:1:1)\) have distinct reductions, so the sum is \(O\).

\emph{The line gives a rational Fermat equation.}
The three distinct conjugates are collinear by the chord law. Their
unique line is Galois invariant and has an equation \(aU+bV+c=0\)
over \(\Q\). Neither \(a\) nor \(b\) can vanish. Otherwise one coordinate
is rational and the cube of the other is rational, so both are rational
by the absence of nontrivial cube roots of unity. Also \(a^3-b^3\ne0\),
since \(a=b\) would make the line contain the additional point \(O\)
at infinity, contradicting B\'ezout's theorem.

Substitution for \(V\) in \(U^3+V^3=1\) yields
\[
             b^3(U^3-1)-(aU+c)^3=0 .
\]
As \(b\ne0\), distinct points on this line have distinct
\(U\)-coordinates. Hence the roots are the three conjugates of \(U\).
Taking their product, and similarly interchanging \(U,V\), gives
\[
 \N_{L/\Q}(U)=\frac{b^3+c^3}{b^3-a^3},\qquad
 \N_{L/\Q}(V)=\frac{a^3+c^3}{a^3-b^3}.
\]
Adding these identities gives
\[
               \N_{L/\Q}(x)^3+\N_{L/\Q}(y)^3=1.
\]
Both norms are nonzero, contradicting Fermat's theorem for exponent
three over \(\Q\). This proves Proposition~\ref{prop:low}.\hfill\(\square\)

\section{Proofs of the main results}\label{sec:proofs}

\subsection{Proof of Theorem~\ref{thm:main}}\label{sec:proof-a}
Fix a prime conductor \(5\le p\le31\). We use Theorem~\ref{thm:cut} and
the height estimate of Proposition~\ref{prop:height}. We use the
notation of Section~\ref{sec:prelim}, with \(m=(p-1)/2\).

\subsubsection{The finite character calculations}\label{sec:test-table}
\begin{lemma}\label{lem:table}
Among the primes \(5\le q<1500,\ q\ne p\), omit \(\mathcal W\) for the
moment. The scalar test at \(i=3\) passes throughout. The exceptions
to \(H_1=1\) and \(H_2=1\) are as follows.
\[
\begin{array}{crll}
\toprule
p&g&H_1\ne1&H_2\ne1\\\midrule
5&2&\text{none}&461\\
7&3&61&211\\
11&2&761&137\\
13&2&151,241&\text{none}\\
17&3&5,61,1237&1217\\
19&2&67,181,193,337&127,367\\
23&5&\text{none}&347\\
29&2&11,43,211&113\\
31&3&11,379,541&13,29,61,73,691,1213\\
\bottomrule
\end{array}
\]
In the third column, set aside \((31,11)\). In the other entries
\(H_3=1\). The order of \(q\) modulo \(p\) is \(p-1\) or the odd
integer \((p-1)/2\), except at \((13,151),(17,1237)\), where
\(H_1\) is respectively \(X-33,X-546\) with roots of orders \(6,4\).
In the fourth column the tests give \(H_i=1\) for
\(i=4,6,8\), using \(4,6,10\) instead at \((19,127)\)
and \(4,10,12\) at \((31,61)\). For \(\mathcal W\) one has
\(H_2=1\) and \(H_1=X-1\).
\end{lemma}
\begin{proof}
The routine \texttt{reduction} starts with the \(237\) primes in the
range and omits \(p\). It checks \((11,5)\) separately. The routine
\verb|check_new_support| checks the other three pairs in \(\mathcal W\).
For each \(i,b\), start with \(p-1\)
zero coefficients. For \(a\) from \(\lceil pq/b\rceil\) to \(pq-1\)
coprime to \(pq\), add \(\lfloor ba/(pq)\rfloor(a\bmod q)^{-i}\)
to coefficient \(-\log_g(a\bmod p)\bmod(p-1)\). Take successive
polynomial gcds, stopping at the first constant gcd. These operations
in \(\F_q\) give the table and the replacement tests above.
\end{proof}

\subsubsection{Simultaneous reduction at the exponent}\label{sec:red}
Use signed coordinates, so we now have
\begin{equation}\label{eq:signed}
              x^q+y^q+z^q=0,\qquad xyz\ne0 .
\end{equation}
The sign change preserves height. At each finite place of \(K\),
scale locally so that the minimum coordinate valuation is zero. This avoids the need to assume that the ideal generated by the coordinates is principal.
At most one coordinate can then have positive valuation. All
statements about vanishing, units and valuations of individual
linear factors use this local convention. The ratios used globally
are independent of these choices. Put \(A=\OO_K/q\OO_K\) and
read the reduction in each factor using its local representative.
It is reduced because \(q\ne p\). In \(A\) one has \(x+y+z=0\) by
injectivity of Frobenius. Over \(\Fbar\) there are \(p-1\) components,
permuted regularly by \(G_p\). We pair each component with the one
obtained by \(\tau^m\), denoting this operation by a bar.

\begin{proposition}\label{prop:patterns}
For \(5\le q<1500,\ q\ne p\), a triple as in \eqref{eq:signed} has one of
the following two reductions.
\begin{enumerate}
\item[\textup{(D)}] The same coordinate vanishes in all \(p-1\) components.
\item[\textup{(E)}] In each component, up to a common scalar, the signed
coordinates are \(1,\rho,\rho^2\) in some order, with \(\rho\) a
primitive cube root. Except possibly for \((29,7)\), conjugation inverts the ratios of distinct
coordinates. Writing \(d=\ord_p(q)\), this requires either
\(d\) odd and \(q\equiv1\bmod3\), or \(d\equiv2\bmod4\)
and \(q\equiv-1\bmod3\).
\end{enumerate}
\end{proposition}

\begin{proof}
Choose \(b\) generating \(\F_q^\times\), with \(1<b<q\). Consider
\[
        \alpha=\frac{x+\zeta^b y}{x+\zeta y}.
\]
Away from \(q\), any two factors in
\(\prod_{a=0}^{q-1}(x+\zeta^a y)=-z^q\) are coprime, since differences
of distinct \(q\)-th roots are units there. Each valuation is thus a
multiple of \(q\). Above \(q\), set \(\pi=\zeta-1\) and use
\(v(\pi)=1,\ v(q)=q-1\) in \(L\).
If \(z\) is a unit, then \(x+y\) is a unit. If \(z\) vanishes in the
residue field, \(x,y\) are units and, for the valuation in \(K\)
normalized by \(\ord(q)=1\),
\begin{equation}\label{eq:lte}
           \ord(x+y)=q\ord(z)-1\ge q-1 .
\end{equation}
Indeed, expanding \(x^q+y^q\) around \(x=-y\), the linear term has
strictly smallest valuation. In this case each \(x+\zeta^a y\), \(a\ne0\),
has \(v=1\). Hence \(\alpha\) is a unit above \(q\) and \([\alpha]\in\SSS\).
In the latter case
\[
 \alpha-\frac{\zeta^b-1}{\zeta-1}
   =\frac{(x+y)(\zeta-\zeta^b)}{(x+\zeta y)(\zeta-1)}
   \equiv0\pmod{q\OO_{L,v}},
\]
since the valuation is at least \((q-1)^2-1\ge q-1\).

\smallskip\noindent\emph{Extracting coefficients.}
We have
\[
   \OO_L/q\OO_L=A[T]/(T^{q-1}),\qquad \zeta=\exp T ,
\]
by the cyclotomic polynomial modulo \(q\) and the inverse substitutions
\(T=\log(1+\pi)\), \(\pi=\exp T-1\), truncated in degrees below \(q-1\).
For a class represented by units at all places above \(q\), with reduction
\(f(T)\), take
\[
             D_k(f)=k!\,[T^k]\log(f(T)/f(0)),\qquad 1\le k\le q-2.
\]
These are additive on products and kill \(q\)-th powers, since a
\(q\)-th power of a unit reduces to a constant. They therefore act on
the \(\Delta\)-stable subspace of \(\SSS\) admitting these representatives.
If \(\zeta\mapsto\zeta^a\), the parameter \(T\) goes to \(aT\).
Thus the \(G_q\)-character of the target is \(\omega^k\), and \(G_p\)
acts on \(A\) in the usual way.

Write \(D_k(\alpha)=(b^k-1)c_k\), where the scalar is nonzero.
Componentwise, if \(z\ne0\) in the residue field, put \(t=y/(x+y)\)
and \(w=t(1-t)\). Then \(c_k\) is the \(k\)-th derivative at zero of
\(\log(1+t(\exp T-1))\). In particular
\[
 c_1=t,\qquad c_2=w,\qquad c_3=w(1-2t).
\]
If \(z=0\) in the residue field, the reduced geometric sum
\((\zeta^b-1)/(\zeta-1)\), divided by \(b\), is \(H(bT)/H(T)\)
with \(H(T)=(\exp T-1)/T\). Hence use instead
\(\log((\exp T-1)/T)\), giving \(c_1=1/2,c_2=1/12,c_3=0\).
Here we cancel the factor \(T\) in the power series before reduction,
so these coefficients only involve factorials through \((k+1)!\).

\smallskip\noindent\emph{Even coefficients.}
Apply Lemma~\ref{lem:table} to each cyclic ordering.
At even \(i\) with \(H_i=1\), the part of \(\SSS\) on which \(G_q\)
acts by \(\omega^i\) and \(\tau^m\) acts by \(-1\) is zero by
\eqref{eq:kummer} and the odd unit calculation. This also holds
on \(\mathcal W\) since the \(G_q\)-action and the involution still
admit projections. Hence \(c_i=\bar c_i\). Ordinarily use \(i=2\).
In the last column use the indicated three replacement indices.
When \(z\ne0\) the recurrence
\(c_{k+1}=t(1-t)\,dc_k/dt\), obtained by differentiating the generating
series, gives
\begin{align*}
 c_4&=w-6w^2,\\
 c_6&=w-30w^2+120w^3,\\
 c_8&=w-126w^2+1680w^3-5040w^4,\\
 c_{10}&=w-510w^2+17640w^3-151200w^4+362880w^5 .
\end{align*}
If different \(w,w'\) give equal \(c_4,c_6\), dividing differences by
\(w-w'\) gives \(w+w'=1/6\) and \(ww'=-1/180\).
The divided differences of \(c_8\) and \(c_{10}\) then equal \(10/3\)
and \(-84/5\), respectively, nonzero at the primes in question.
At \((31,61)\), use \(c_4,c_{10},c_{12}\). Equality of \(c_4\)
at distinct arguments again gives \(w+w'=1/6\). Writing \(v=ww'\),
the divided differences of \(c_{10},c_{12}\) reduce modulo \(61\) to
\(47+19v+52v^2,\ 51+50v\), which are coprime. For this calculation
use \(c_{k+2}=w(1-6w)c_k'(w)+w^2(1-4w)c_k''(w)\) for even \(k\).
If \(z=0\) in the residue field, the special expansion gives
\(c_2=1/12\ne0\). In the cases where we use the replacement vector,
we have \(q\ge13\) and the same expansion gives \(c_4=-1/120\ne0\).
Thus the test value \(c_2\), or the replacement vector
of the three indicated even coefficients, is zero precisely when \(x\) or \(y\) vanishes.
For the replacement vector use separation
from \(w=0\). Across all three cyclic orderings the zero pattern
therefore identifies the vanishing coordinate, if any. Conjugate
components have the same pattern. In a pair with no vanishing
coordinate, equality of the even tests gives
\[
                         \bar t=t\quad\text{or}\quad \bar t=1-t .
\]

\smallskip\noindent\emph{The pairs in \(\mathcal W\) and \((31,11)\).}
At a place with no vanishing coordinate, lift \(t\) by \(u=y/(x+y)\).
Since \(-z/(x+y)\equiv1\bmod q\), we have
\(u^q+(1-u)^q\equiv1\bmod q^2\). Hence \(t\) is a root modulo \(q\) of
\[
 M_q(T)=\frac{T^q+(1-T)^q-1}{qT(T-1)}.
\]
For \(q=5,7,11\), respectively, reduction gives
\[
\begin{aligned}
 M_5&=T^2-T+1,\\
 M_7&=(T+2)^2(T+4)^2,\\
 M_{11}&=(T^2+T+1)(T^2+8T+3)(T^2-T+1)(T^2-T+4).
\end{aligned}
\]
All the quadratic factors at \(5,11\) are irreducible.
At \((23,11),(31,11)\) the prime \(11\) is inert, with residue
degrees \(22,30\). A vanishing coordinate then gives (D).
Otherwise conjugation on the residue field is Frobenius to the
power \(11,15\), respectively. It cannot fix \(t\), which has
degree two. Thus \(\bar t=1-t\) for each ordering, as required below.

At \((11,5),(31,5)\) the residue degrees \(5,3\) are odd,
so every component has a zero. At \((29,7)\) the only possible
slopes with no zero are \(3,5\), both satisfying \(t^2-t+1=0\).
For these three pairs the equality \(H_1=X-1\) gives
\[
         (\tau-1)^2(c_1+\bar c_1)=0.
\]
Indeed \(\tau-1\) kills the corresponding odd class group part and
also the odd unit part in \eqref{eq:kummer}, so their extension
is killed by its square. Along the cyclic list of components the
values therefore have constant first difference. A nonconstant list
has at least \(q\) values, whereas the possible values lie in
\(\{0,1,2\}\) at \(5\) and \(\{0,1,2,3,6\}\) at \(7\).
Thus the sum is constant for every ordering. If a coordinate vanishes
somewhere, rotate it to position \(y\). The sum is then zero, forcing
that same coordinate to vanish everywhere. This gives (D). The only
other possibility is \((29,7)\) with the stated sixth-root slopes,
which gives (E) without needing conjugate inversion.

\smallskip\noindent\emph{Odd coefficients for the remaining pairs.}
The scalar test at \(3\) kills the \([3,1]\)-part of \(\SSS\), so
the sum of \(c_3\) over the components is zero.
Suppose first that \(H_1=1\). The only part of \(c_1+\bar c_1\) left by the odd
tests is the trivial \(G_p\)-character. Thus this sum is constant.
If a coordinate vanishes somewhere, rotate so that it is \(y\).
Then \(c_1+\bar c_1=0\) on that pair, hence everywhere. A pair without
zeros would give \(2t\) or \(1\), both nonzero. A pair where \(x\) or
\(z\) vanishes gives \(2\) or \(1\). This proves (D).

Otherwise all entries are nonzero. If \(c_1+\bar c_1\ne1\) for some
ordering, every pair must have \(\bar t=t\), with the same
\(t\ne1/2\) across all components. The sum of \(c_3\) is then
\((p-1)w(1-2t)\ne0\), a contradiction. Thus \(\bar t=1-t\) in every
ordering.

Suppose now \(H_1\ne1\). The tests at \(3\), including \(H_3=1\),
give \(c_3+\bar c_3=0\) pairwise. On a pair without zeros it follows that
\(2w(1-t-\bar t)=0\), so \(\bar t=1-t\).
If the order is \(p-1\) or is odd and equal to \((p-1)/2\), then Frobenius and conjugation together permute all components
transitively. Hence a coordinate vanishing anywhere vanishes everywhere.
In the two remaining cases \(c_1+\bar c_1\) is a constant plus a
\(\tau\)-eigenvector with eigenvalue of order \(6\) or \(4\) by
Lemma~\ref{lem:table}. A nonzero such eigenvector has at least four
distinct values because \(\tau\) permutes components regularly.
But \(c_1+\bar c_1\) takes values only in \(\{0,1,2\}\), by the
pairwise relation and the zero patterns. It is therefore constant.
Again, if a coordinate vanishes somewhere, rotating it into the
position of \(y\) gives (D).

For all cases above where \(\bar t=1-t\) was obtained on each
nonvanishing pair, the argument applies to every cyclic ordering.
In this case a cyclic permutation sends \(t\) to \(1/(1-t)\).
Applying the same relation to this slope gives
\[
                \frac1t+\frac1{1-t}=1,\qquad t^2-t+1=0 .
\]
Since \(t=-y/z\), this proves the cube-root assertion, including the
inversion under conjugation.

Finally let \(d=\ord_p(q)\). At the exception \((29,7)\)
one has \(d=7\) and \(q\equiv1\bmod3\).
For odd \(d\), Frobenius to the
power \(d\) fixes the ratios, forcing \(q\equiv1\bmod3\).
For even \(d\), Frobenius to the power \(d/2\) acts by conjugation.
Thus \(q^{d/2}\equiv-1\bmod3\), forcing \(d/2\) odd and
\(q\equiv-1\bmod3\).
\end{proof}

\subsubsection{Eliminating prime exponents at least 37}\label{sec:large}
Assume \(q\ge37\) and put \(h=h(x:y:z)\).
For \(p\le31\), Theorem~\ref{thm:cut} gives \(q<1500\), and
Proposition~\ref{prop:height} gives \(h<22.33\) using
\(\log p\le\log31\) and \(q\ge37\).
In particular Proposition~\ref{prop:patterns} applies.
For any nonzero \(a\in K\) satisfying \(\ord_v(a)\ge d\ge0\) for all
\(v\mid q\), we have \(h(a)=h(1/a)\ge d\log q\), since these places
have total normalized weight one.

In (D), take \(z\) to vanish above \(q\). The nonzero element \(1+x/y\)
satisfies \eqref{eq:lte} everywhere above \(q\), hence
\[
                 h\ge(q-1)\log q-\log2>22.33 .
\]

In (E) define \(R=(x+z)/(y+z)\). Both sums are local units above \(q\).
Away from \(q\), the factorization in Section~\ref{sec:red} gives
valuations in \(q\Z\) for each sum after local scaling. The scaling
cancels in \(R\). As the ramification indices in \(L/K\) divide
\(q-1\), the valuations of \(R\) in \(K\) are multiples of \(q\).
Since \(q\nmid h_K\), the ideal root is principal and \(R=uB^q\) for
\(u\in E_K=\OO_K^\times\), \(B\in K^\times\).
Now \(u/\bar u\in\mu_{2p}\), and raising to \(q\) permutes this group.
Thus
\[
                  R/\bar R=A_0^q,\qquad A_0\in K^\times .
\]
Modulo every place above \(q\), \(R\) reduces to \(y/x\), a primitive
cube root, and \(\bar R\) to its inverse. Thus \(A_0^q\), hence
\(A_0\) by Frobenius, reduces to a primitive cube root. Since
\(\mu_3\not\subset K\), the element \(A_0^2+A_0+1\) is nonzero. We obtain
\[
  \log q\le h(A_0^2+A_0+1)\le2h(A_0)+\log3,\qquad
  qh(A_0)\le2h(R)\le2h+2\log2 .
\]
The maximum norm of \((x+z,y+z)\) is at most that of \((x,y,z)\)
at finite places and at most twice that norm at infinity. Thus
\(h(R)\le h+\log 2\).
Consequently
\begin{equation}\label{eq:amp}
                     h\ge\frac q4\log(q/3)-\log2 .
\end{equation}
At \(q=37\) the right side is greater than \(22.54\), and it increases
thereafter. This contradicts \(h<22.33\) and completes the argument for
the large primes.

\subsubsection{Unramified classes for the smaller primes}\label{sec:units}
Throughout Sections~\ref{sec:units}--\ref{sec:descent} suppose
\(5\le q<37,\ q\ne p\). Write \(\UU^s\) and \(\UU^{-s}\)
for the \(+1\) and \(-1\) eigenspaces of \(s\). We continue to use
\emph{even} and \emph{odd} for the action of \(c\).

\begin{proposition}\label{prop:unram}
Outside \(\mathcal W\), the following tables contain all possible
characters of \(\UU^s\). Omitted pairs outside \(\mathcal W\)
have \(\UU^s=0\).
\[
\begin{array}{rrl@{\qquad}rrl}
\toprule
p&q&\text{possible characters}&p&q&\text{possible characters}\\\midrule
 5&17&[14,16]&13&31&[18,5],[20,30]\\
 5&19&[8,18]&17&5&[0,3]\\
11&31&[14,4],[16,2],[22,2]&17&19&[8,18]\\
13&7&[4,3]&17&23&[10,22],[16,22]\\
13&19&[2,12],[8,7]&19&13&[8,3]\\
13&29&[4,28]&&&\\
\bottomrule
\end{array}
\]
\[
\begin{array}{rrl@{\quad}rrl}
\toprule
p&q&\text{possible characters}&p&q&\text{possible characters}\\\midrule
29&11&[0,10]&31&7&[2,4]\\
29&17&[10,16]&31&11&[0,3],[0,9],[2,4],[6,9],[8,9]\\
29&19&[12,18]&31&13&[6,3]\\
29&31&[14,30]&31&19&[8,7]\\
\bottomrule
\end{array}
\]
Define \(\mathcal B\) to be the nine pairs in the first table
other than \((17,5),(19,13)\), together with the four pairs at
\(p=29\) in the second table and \((31,7)\). We have
\(\UU^{-s}=0\) on
\[
 \mathcal B\cup\{(11,5),(23,5),(29,5),(29,7),(31,5)\}.
\]
At \((31,11)\) the only possible character of \(\UU^{-s}\)
is \([5,8]\). For \((29,7),(31,5)\), \(\UU^s\) is even.
\end{proposition}

\begin{proof}
First consider the semisimple cases. For \(\UU^s\), run over
\(i=0,2,\ldots,q-3\). For an odd character, \(i=0\) gives zero by
the norm to \(K\), and for \(i>0\) only roots of \(H_i\) can remain
by the first sequence in \eqref{eq:kummer}. The routines \texttt{support} and \verb|check_new_support|
find such roots only for
\[
\begin{gathered}
 (7,13),\ (7,19),\ (7,29),\ (11,17),\ (13,17),\ (19,11),\ (19,13),\ (19,31),\\
 (31,11),\ (31,13),\ (31,17),\ (31,19),\ (31,23),\ (31,29).
\end{gathered}
\]
For an even character use the dual \([1-i,\beta^{-1}]\) by
\eqref{eq:kummer}. If \(\beta=1\), the case \(i=0\) vanishes by
the norm to \(\Q\), and the other cases pass the scalar test at \(1-i\)
with index reduced modulo \(q-1\). Otherwise keep only the inverses
of the roots of \(H_{1-i}\).
All nonconstant gcds in this last step are linear except for
\(H_1=X^2+2X+9\) at \((31,11)\), with roots \(4,5\).
The inverses \(3,9\) account for the two entries at index zero.

We show below that \(q\nmid\#\Cl(L^+)\) for the fourteen pairs
just listed and for all pairs in \(\mathcal B\) and
\(\mathcal W\setminus\{(23,11)\}\).
This kills the even part of \(\Cl(L)/q\Cl(L)\),
since extension after norm to \(L^+\) acts there as \(1+c=2\).
It also kills the even part of \(\Cl(L)[q]\) by the same argument.
Thus all odd classes in \(\UU\) disappear by duality. For
each assertion about \(\UU^{-s}\) where the real class number
has been checked, the remaining even classes have odd index
\(i\) with odd dual of even index \(1-i\). Index zero of the
class group vanishes by the norm to \(K\). All positive even
dual indices \(j\) have \(H_j=1\) in these tests, except at
\((31,11)\) where \(H_6=X+4\), giving the stated dual character.
At \((23,5),(29,5)\) all \(H_i=1\) for \(1\le i\le3\).
Here even classes in \(\UU^{-s}\) vanish by the same dual argument.
Odd classes with index \(3\) vanish by the scalar test and \(H_3=1\),
and index \(1\) vanishes by duality with the \(G_q\)-invariant
class group quotient. No real rank calculation is needed for these two.

\smallskip\noindent\emph{The real class number check.}
Take a completely split prime \(\ell\equiv1\bmod N\) and an
\(r\in\F_\ell^\times\) of order \(N=pq\).
For \(a\in\F_\ell^\times\) define \(\delta(a)\in\F_q\) by
\[
                   (r^p)^{\delta(a)}=a^{(\ell-1)/q}.
\]
It is additive on products and zero on \(q\)-th powers.
Put \(E^+=\OO_{L^+}^\times\), let \(A_d=\{a:1\le a\le d/2,\ (a,d)=1\}\)
and write
\[
 U_d(b)=(1-\eta^{bN/d})(1-\eta^{-bN/d}).
\]
Use the real circular units \(U_N(b)\) for \(b\in A_N\), and
\(U_d(b)/U_d(1)\) for \(d=p,q\) and \(b\in A_d\setminus\{1\}\).
The elements at \(N\) are units because \(N\) has two prime factors,
and the ratios at prime conductors are units as well.

The simultaneous residues in the places \(\eta\mapsto r^a\),
\(a\in A_N\), define a linear map from \(E^+/(E^+)^q\) to
\(\F_q^{A_N}\) by applying \(\delta\) at each place.
For the displayed units the entry in row \(a\) and column \((d,b)\) is
\[
   \delta(D(abN/d))-\mathbf1_{d\ne N}\,\delta(D(aN/d)),
     \qquad D(k)=(1-r^k)(1-r^{-k}).
\]
Exact row reduction modulo \(q\) in \texttt{units} gives
\begin{equation}\label{eq:ranks}
\begin{array}{rrrrr@{\qquad}rrrrr}
\toprule
p&q&\ell&r&\text{rank}&p&q&\ell&r&\text{rank}\\
\midrule
5&17&1021&12&31&13&19&8893&2005&107\\
5&19&191&2&35&13&29&5279&547&167\\
7&13&8191&107&35&13&31&42719&32770&179\\
7&19&20483&268&53&17&19&647&4&143\\
7&29&2437&12&83&17&23&6257&2966&175\\
11&17&5237&2547&79&19&11&2927&1749&89\\
11&31&109121&98068&149&19&13&6917&520&107\\
13&7&23297&1135&35&19&31&161387&62798&269\\
13&17&15913&6849&95&&&&&\\
\bottomrule
\end{array}
\end{equation}

For the new rows use all listed split primes together. A pair
\((\ell,r)\) specifies the residue map above. The rank is for the
stacked matrix, with the extra row described below at \((31,5)\).
\begin{equation}\label{eq:more}
\begin{array}{rrllr}
\toprule
 p&q&(\ell,r)&(\ell',r')&\text{rank}\\\midrule
29&7&(2437,1659)&(6091,2071)&83\\
29&11&(1277,16)&&139\\
29&17&(17749,16723)&&223\\
29&19&(1103,9)&&251\\
29&31&(16183,15652)&&419\\
31&5&(311,4)&\delta_{31}&59\\
31&7&(1303,64)&(3907,375)&89\\
31&11&(683,25)&(2729,256)&149\\
31&13&(1613,81)&(6449,1046)&179\\
31&17&(4217,256)&&239\\
31&19&(2357,16)&(7069,4096)&269\\
31&23&(18539,961)&&329\\
31&29&(16183,15652)&&419\\
\bottomrule
\end{array}
\end{equation}
At \((31,5)\) the first matrix has rank \(58\). Use also the place
over \(31\) with \(\eta\mapsto2\), so \(\zeta\mapsto2\).
Define \(2^{\delta_{31}(u)}=u^6\bmod\mathfrak l\). In the columns
of conductor \(31\) reduce the ratios by geometric sums to \(b^2\).
All other columns admit direct substitution. The resulting rank is \(59\).
In each case the rank equals \(m(q-1)-1=[L^+:\Q]-1\), the dimension
of \(E^+/(E^+)^q\) by Dirichlet's unit theorem. Thus the indicated
units span this space. Writing \(C^+\) for the group of real circular
units, we obtain \(E^+=C^+(E^+)^q\), so \(q\nmid[E^+:C^+]\).
Sinnott's index formula \cite[Theorem~4.3.4]{Sh} gives
\([E^+:C^+]=\#\Cl(L^+)\) since \(N\) has exactly two prime factors.

\smallskip\noindent\emph{The unit test at \((11,5)\).}
Here \(E^+/(E^+)^5\) has dimension \(19\). Use the same \(25\)
unit columns and combine the following three maps, which vanish
on fifth powers.
\begin{enumerate}
\item Apply the split residues for \((\ell,r)=(331,67)\) to
\(u\sigma_2(u)\). Thus add rows \(a\) and \(12a\), reducing the
second index modulo \(55\) up to sign.
\item Apply \(D_2\) from Section~\ref{sec:red} to \(u\) and take
its ten coordinates in \(\F_5[X]/(\Phi_{11}(X))\), with
\(X=\eta^5\), \(\zeta=\eta^{11}\) and \(\eta=X^{-2}\zeta\)
in the truncated ring. On the columns of conductor \(11,5,55\)
respectively the entries in this ring are
\[
             0,\qquad (b^2-1)/6,\qquad
             -2b^2\,\frac{X^{-2b}}{(1-X^{-2b})^2}.
\]
Indeed the middle formula comes from twice the logarithm of the
normalized geometric sum. The last follows by taking two logarithmic
derivatives of the two factors. One may expand the reciprocal using
\(1/(1-v)=-\sum_{j=0}^{10}jv^j/11\) for \(v=X^{-2b}\).
\item At the place \(\mathfrak l\) over \(11\) with
\(X\mapsto1,\ \zeta\mapsto3\), use the homomorphism
\(3^{\delta_{11}(u)}=u^2\bmod\mathfrak l\).
Here \(3\) has order five in \(\F_{11}^\times\).
The ratios of conductor \(11\) reduce to \(b^2\) by geometric
sums. In the other columns substitute \(\eta\mapsto3\).
\end{enumerate}
The routine \texttt{special} gives successive ranks \(14,18,19\)
after adjoining these blocks of \(20,10,1\) rows. The same index
argument applies, and the combined map is injective. This completes
the class number checks and the proposition.
\end{proof}

\begin{lemma}\label{lem:detect}
For each pair in \eqref{eq:ranks} or \eqref{eq:more}, even classes in
\(\SSS\) are detected by the joint collection of labels at the
specified places. For a row of \eqref{eq:ranks} and a subspace on
which all of \(\Delta\) acts by scalars, one such prime suffices.
\end{lemma}
\begin{proof}
For a finite place \(\mathfrak l\mid\ell\), extend the label by
\[
 \delta_{\mathfrak l}([a])=
   \delta\big((a\,\ell^{-\ord_{\mathfrak l}(a)})\bmod\mathfrak l\big).
\]
This is well defined on classes because \(\ell\) is a uniformizer
and the label kills \(q\)-th powers. At the extra place over \(31\) use a local uniformizer instead of \(\ell\). The even part of \(\SSS\)
comes from units by the preceding class number calculation.
It comes in fact from \(E^+\) by taking the norm under \(c\)
and inverting two modulo \(q\). The full ranks in \eqref{eq:ranks} and \eqref{eq:more}
give injectivity on those units. Finally, Galois conjugation
permutes the places transitively, and all residue identifications
with \(\F_\ell\) are canonical. On a scalar subspace, zero at
one split place therefore implies zero at all its conjugates.
\end{proof}

\paragraph*{Conductor 23 and exponent 11}
For this pair we use the smaller field \(M=\Q(\zeta_{11})\).
At a prime \(\mathfrak l\) of \(L\) over \(23\), use the label
\(\delta_{\mathfrak l}\) as in Lemma~\ref{lem:detect}, with
uniformizer \(\zeta_p-1\) and \(2^{\delta(x)}=x^2\) in \(\F_{23}\).
This is possible since \(2\) has order \(11\) modulo \(23\).

\begin{lemma}\label{lem:wild}
At \((23,11)\) the only possible \(G_{11}\)-index of \(\UU^{-s}\)
is \(9\). A class in \(\UU^s\) whose labels vanish at every prime
over \(23\) is zero.
\end{lemma}
\begin{proof}
Here \(\tau\) has order \(22\). The tests give \(H_i=1\) for all
nonzero even indices and \(H_i=X-1\) for odd indices.
This can be checked with \(b=2\) alone. Since
\(X^{11}\pm1=(X\pm1)^{11}\) in \(\F_{11}[X]\), it suffices to
evaluate \(T_{i,2}(-1)\) at \(i=2,4,6,8\), giving \(3,10,5,7\),
and to check \(T_{i,2}(1)=0\) with derivatives \(3,8,6,6,9\)
at \(i=1,3,5,7,9\), respectively. The simple roots give
annihilation by \(\tau-1\) on the odd part at odd indices
without assuming semisimplicity of \(G_{23}\).
Consequently the odd part of the class group quotient at an even
index vanishes, including index zero by the norm to \(K\). The same
holds for \(11\)-torsion. By \eqref{eq:kummer}, \(\UU^s\) is even
and \(\UU^{-s}\) is odd. The full index \(1\) in \(\UU\) vanishes
by duality with the index zero class group quotient.

In fact \(\tau\) acts trivially on \(\UU\). For the even part
use duality with the odd class group quotient, annihilated by
\(\tau-1\) at every odd index. For the odd part use the first
sequence in \eqref{eq:kummer}. The odd unit contribution can
occur only at the already excluded index \(1\).

Let \([a]\in\UU\) have index \(i\ne1\). Write
\(\tau a/a=b^{11}\), so \(\N_{L/M}b\in\mu_{11}\).
For \(\sigma=\sigma_g\), with \(g\) now a generator modulo \(11\),
put \(r\equiv g^i\bmod11\) and write \(\sigma a=a^r d^{11}\).
Commutativity gives
\[
 \frac{\sigma b}{b^r}=\zeta^j\frac{\tau d}{d}
\]
for some \(j\). Taking norms to \(M\) gives
\((\N_{L/M}b)^{g-r}=1\), since \(11\mid22\). Thus the norm is one.
Hilbert's Theorem 90 gives \(b=\tau e/e\), whence \(a/e^{11}\in M\).
The representative has valuations divisible by \(11\) away from
\(23\), since \(L/M\) is unramified there. As \(M\) has class number
one it may be replaced by a \(23\)-unit. We can take its index \(i\)
projection since the map from classes of \(23\)-units to classes in
\(L\) is \(G_{11}\)-equivariant.

Use the following elements of \(M\).
\[
 u=2+\zeta+\zeta^{-1},\qquad \gamma=1+\zeta+\zeta^3 .
\]
Their norms to \(\Q\) are \(1,23\) respectively. In particular
the ten conjugates of \(\gamma\) generate the ten distinct prime
ideals over \(23\). The derivatives in Section~\ref{sec:red}, in
order from \(1\) to \(9\), are
\[
\begin{array}{c|rrrrrrrrr}
 u&0&6&0&8&0&6&0&2&0\\
 \gamma&5&4&4&9&1&7&5&7&0 .
\end{array}
\]
For example for \(f=\sum_j a_j\zeta^j\) expand
\(\sum_{k=0}^9(\sum_j a_j j^k)T^k/k!\) and divide its derivative
by itself. The \(k\)-th derivative of the logarithm is
\((k-1)!\) times coefficient \(k-1\) of this quotient.
The four nonzero even derivatives of \(u\) account for all
four real unit dimensions by Dirichlet's theorem. The only other
unit dimension comes from \(\zeta\) at index \(1\).

All these derivatives vanish on the unramified classes under
consideration. Indeed the local eleventh root of a unit lies
in an unramified extension at \(11\). Its eleventh power modulo
\(11\) is constant in the truncated ring after extension of the
residue field. The embedding of the original truncated ring there
is injective. Thus the entries for \(\gamma\) exclude indices
\(3,5,7\), where there is no unit contribution and only one line
from the conjugates of \(\gamma\). This proves the first assertion.
Index zero is generated by the norm \(23\), and is also excluded.
The polynomial \((1+T)^{11}-23\) is Eisenstein at \(11\).
A root would force ramification index divisible by \(11\), whereas
\(L\) and its unramified extensions have absolute index \(10\) there.

Finally write \(P_i=\sum_{a=1}^{10}a^{-i}\sigma_a\) on classes,
so \(P_i/10\) is the idempotent projecting to index \(i\).
At \(\mathfrak l\) with \(\zeta\mapsto2\) the matrices of
\((D_i,\delta_{\mathfrak l})\) on \(P_i[u],P_i[\gamma]\) are
\[
\begin{array}{c|cccc}
i&2&4&6&8\\ \hline
 &\begin{pmatrix}5&7\\0&4\end{pmatrix}
 &\begin{pmatrix}3&2\\6&6\end{pmatrix}
 &\begin{pmatrix}5&4\\6&6\end{pmatrix}
 &\begin{pmatrix}9&4\\2&3\end{pmatrix}\\[3pt]
\det\bmod11&9&6&6&8
\end{array}
\]
For the first row use \(10D_i(f)\). For the second substitute
\(\zeta\mapsto2^a\). At the unique zero of a conjugate of
\(\gamma\), its unit part is \(-1\) divided by the product of
the nine nonzero residues, since
\(23/(\zeta_p-1)^{22}\equiv22!\equiv-1\bmod\mathfrak l\).
The script \verb|wild_23_11.py| gives these matrices.
If the original labels vanish everywhere above \(23\), so do
the labels of every projection, since \(\sigma_a\) fixes the
chosen uniformizer. Invertibility proves the second assertion.
\end{proof}

\subsubsection{The cube-root pattern at the smaller primes}\label{sec:small}
For \(q\) as in Section~\ref{sec:units}, put \(n=(q-1)/2\).
For \(1\le i\le n\) define
\[
 \lambda_i=(1-\zeta^i)(1-\zeta^{-i}),\qquad
 F_i(t)=(t-\zeta^i)(t-\zeta^{-i})=(1-t)^2+\lambda_i t.
\]
These coefficients belong to \(F\). At every \(v\mid q\) of \(L\),
\(v(\lambda_i)=v(\lambda_i-\lambda_j)=2\) for \(i\ne j\). Indeed the
difference is a root of unity up to sign times
\((1-\zeta^{i-j})(1-\zeta^{i+j})\). The same elements are units away
from \(q\). We will use the following two facts.
\begin{enumerate}
\item If \(t\in F^\times\), \(t^q\ne1\), and \(w(1-t^q)\in q\Z\)
at all finite \(w\nmid q\) of \(L\), then
\(w(F_i(t)/F_j(t))\in q\Z\) at these places. For \(w(t)<0\) the
two valuations of the forms are \(2w(t)\). Otherwise at most one
factor of \(t^q-1=\prod_{a=0}^{q-1}(t-\zeta^a)\) has positive valuation,
and that valuation is divisible by \(q\).
\item A ratio in \(F^\times\) with valuations divisible by \(q\)
away from \(q\), and congruent to \(1\) modulo \(\pi^{q+1}\) at
all \(v\mid q\), represents a class in \(\UU^s\).
Indeed the local logarithm divided by \(q\) has valuation at least
\(2>v(q)/(q-1)\), so its exponential gives a local \(q\)-th root.
Away from \(q\), remove a \(q\)-th power of a uniformizer. Adjoining
a \(q\)-th root of a unit is unramified there, by separability on
reduction.
\end{enumerate}

\begin{proposition}\label{prop:eqsmall}
Pattern \textup{(E)} is impossible at the smaller primes.
\end{proposition}
\begin{proof}
There are \(24\) eligible pairs by Proposition~\ref{prop:patterns}.
First take the cyclic slopes \(t=-x/y,\ t'=-y/z,\ t''=-z/x\).
They reduce to the same primitive sixth root at each place above
\(q\). Define
\[
 C_i(t)=\frac{t-\zeta^i}{t-1},\qquad
 V_i(t,t')=\frac{C_i(t)}{C_i(t')}.
\]
Then \([V_i]\in\UU\). Away from \(q\) this follows from the
factorization of \(t^q-1\) as above, and at \(q\) we have
\(V_i\equiv1\bmod\pi^q\), since \(t-t'\) has valuation at least
\(q-1\) and \(C_i(t)=1+(1-\zeta^i)/(t-1)\).
For the borderline depth \(q\), the polynomial
\(((1+\pi Y)^q-V_i)/\pi^q\) is integral and monic with
nonzero constant derivative modulo \(\pi\), since \(v(q)=q-1\).
Its roots are therefore obtained in an unramified extension.
The same argument works for any two of the three slopes.

At \((23,11),(29,7)\) work at a prime over \(p\). The residue
field is \(\F_p\) since \(q\mid p-1\). Permute the coordinates
so \(y,z\) are nonzero after local normalization. The only
\(t\in\F_p\) with \(t^q-1\in(\F_p^\times)^q\) is \(0\) in each case.
Thus \(x\) vanishes and \(t''=\infty\) in the residue field.
The class of \(W_i=V_i(t,t'')/sV_i(t,t'')\) belongs to
\(\UU^{-s}\), and its representative reduces to \(\zeta^{2i}\).
For \((29,7)\) this is impossible for \(i=1\) since
\(\UU^{-s}=0\) and \(q^2\nmid p-1\).
For \((23,11)\), Lemma~\ref{lem:wild} gives
\([W_2]=\sigma_2[W_1]=2^9[W_1]\).
But the residue labels satisfy \(\delta(W_2)=2\delta(W_1)\)
with \(\delta(W_1)\ne0\), and \(2^9\not\equiv2\bmod11\).
For instance, at \(\zeta\mapsto2\) the actual labels are \(4,8\),
whereas \(2^9\cdot4\equiv2\bmod11\).

For the remaining pairs we use split auxiliary primes.
Put \(t=-x/y\). Then \(1-t^q=-(z/y)^q\), and
\(D=t^2-t+1\equiv0\bmod q\) everywhere above \(q\).
Take \(d_i=\lambda_i-1\). These are global units since
\[
           d_i=-\zeta^{-i}\frac{1+\zeta^{3i}}{1+\zeta^i},
\]
and each \(1+\zeta^a\) for \(q\nmid a\) has norm one in \(\Q(\zeta)\).
We have \(F_i(t)/d_i=t+D/d_i\), a unit at \(v\mid q\). The difference
of two such expressions has valuation at least \((q-1)+2=q+1\).
Thus, writing \(J_i=F_i(t)/d_i\), we have \([J_i/J_j]\in\UU^s\).
Use the indices \(k=2,4\) subject to \(k<q-1\) and omit \(k=2\)
at \((31,7),(31,11)\).
For each such \(k\) form the class in additive notation
\[
                   P_k=\sum_{i=1}^n i^{-k}[J_i/J_1].
\]
Since \(k\) is even and \(0<k<q-1\), the weights sum to zero
in \(\F_q\). Indeed, twice that sum is the sum of the \((-k)\)-th
powers in \(\F_q^\times\). As \(t\in K\), \(\sigma_a\) permutes the
\(J_i\) by multiplication by \(a\) on indices modulo sign. Changing
the reference index has no effect. Reindexing gives
\(\sigma_a P_k=a^k P_k\). There are no such indices in the relevant
rows of Proposition~\ref{prop:unram}. Hence each of the indicated classes vanishes.

At each prime \(\ell\) below, \(\ell\equiv1\bmod pq\). Take the place
with \(\zeta\mapsto w\) of order \(q\). Permute signed coordinates
so that \(y,z\) are nonzero in the residue field. Then \(t=-x/y\)
is finite and \(t^q-1\in H=(\F_\ell^\times)^q\), so no form \(J_i\)
vanishes. Enumerate these \(t\) and impose for each indicated \(k\)
\[
 \prod_{i=1}^n
   \left(t+\frac{t^2-t+1}{1-w^i-w^{-i}}\right)^{[i^{-k}]_q}
                      \in H,
\]
where the bracket means least nonnegative residue. This follows
from \(P_k=0\), since the omitted power of \(J_1\) has exponent
divisible by \(q\). The table gives the counts after each test
in \texttt{cube}. A dash means the test is omitted.
\[
\begin{array}{rrrrrrr}
\toprule
p&q&\ell&w&\text{initial}&k=2&k=4\\\midrule
5&29&1451&347&1&0&0\\
5&31&311&91&1&0&0\\
7&5&71&54&1&0&\text{--}\\
7&17&239&132&1&0&0\\
11&17&1871&9&205&8&0\\
11&29&1277&964&1&0&0\\
11&31&683&347&94&4&0\\
13&17&443&123&1&0&0\\
13&23&599&498&1&0&0\\
19&7&2129&1789&463&57&18\\
19&29&1103&512&1&0&0\\
23&5&2531&232&541&110&\text{--}\\
23&13&599&19&157&18&2\\
23&17&3911&555&205&12&0\\
23&31&1427&489&1&0&0\\
29&5&1451&712&361&60&\text{--}\\
31&7&8681&4067&1450&\text{--}&208\\
31&11&683&555&67&\text{--}&8\\
31&17&4217&190&307&28&0\\
31&19&2357&1882&115&6&0\\
31&23&1427&965&1&0&0\\
31&29&7193&289&1&0&0\\
\bottomrule
\end{array}
\]
Let \(S\) be the surviving set in each row. Whenever nonempty, it
excludes zero. Thus all three coordinates are nonzero and the three
cyclic slopes must lie in \(S\). For \((t,a)\in S^2\), write
\(a=-y/z,\ b=-1/a=z/y\). Keep only pairs with
\(b/t\in S,\ t^q=1+b^q\). This leaves no pair at \((19,7),(23,13)\)
or \((31,11)\), and leaves respectively \(90,60,180\) pairs at
\((23,5),(29,5),(31,7)\). For these last three cases
\(\UU^{-s}=0\). Applying this to \(V_i/sV_i\) shows that the vectors
\[
 \left(\left(\frac{t-w^i}{t-w^{-i}}\right)^{(\ell-1)/q}\right)_{i=1}^n
\]
must coincide at \(t,a,b/t\). The routine \texttt{cube} checks
that no triple survives.
\end{proof}

\subsubsection{Descent when one coordinate vanishes}\label{sec:descent}
For (D) take \(z\) to vanish at every place above \(q\).
Starting with \(t=-x/y\) we will preserve the following conditions on
\(t\in F\setminus\{0,1\}\), with valuations taken in \(L\).
\begin{equation}\label{eq:invariant}
 \begin{aligned}
 D_v(t)=v(1-t)&\ge(q-1)^2 &&(v\mid q),\\
 w(1-t^q)&\in q\Z &&(w\nmid q,\ w\text{ finite}).
 \end{aligned}
\end{equation}
They hold initially by \eqref{eq:lte} and \(1-t^q=-(z/y)^q\).
Only \(1\) among the \(q\)-th roots of unity lies in \(F\).
Define
\[
              B_i(t)=\frac{F_i(t)}{\lambda_i}
                  =t+\frac{(1-t)^2}{\lambda_i},\qquad
              R_{ij}=\frac{B_i(t)}{B_j(t)}\quad(i\ne j).
\]
All \(B_i(t)\) are nonzero and are units at every \(v\mid q\). We have
\begin{equation}\label{eq:depth}
 v(1-R_{ij})=2D_v(t)-2,\qquad
  1-R_{ij}=(1-\lambda_j/\lambda_i)\frac{(1-t)^2}{F_j(t)} .
\end{equation}
In particular \([R_{ij}]\in\UU^s\) by Section~\ref{sec:small}.

For \(q=5,\ p=11,17\) impose also
\begin{equation}\label{eq:five}
 \sigma_2(t)\in\{t,1/t\},\qquad
 t\equiv1\bmod\mathfrak l\quad\text{if }p=11,
\end{equation}
with \(\mathfrak l\) the place in the unit test over \(11\).
We verify the initial congruence below. At the following three
pairs we impose the extra condition
\begin{equation}\label{eq:stay}
 t\equiv1\quad\text{at every place above the primes in the indicated row},
 \qquad
 \begin{array}{c|l}
 (23,11)&23\\
 (29,7)&2437,\ 6091\\
 (31,5)&31,\ 311
 \end{array}
\end{equation}
We will check both the initial step and preservation.
Use the additional linear factors
\[
             A_i(t)=\frac{t-\zeta^i}{1-\zeta^i}
                  =1+\frac{t-1}{1-\zeta^i}\qquad (i\ne0\bmod q).
\]
Every ratio \(A_i/A_j\) represents a class in \(\UU\).
Away from \(q\) this follows from the factorization of \(t^q-1\),
with poles canceling in ratios. Above \(q\) the displayed expression
is \(1\) modulo \(\pi^{(q-1)^2-1}\), so the local logarithm
argument applies. In particular \(s\) inverts \(A_i/A_{-i}\), and
its class therefore belongs to \(\UU^{-s}\). Whenever
\(\UU^{-s}=0\) we obtain
\begin{equation}\label{eq:linear}
              A_i/A_{-i}\in L^{\times q},\qquad
              B_i=A_i A_{-i}.
\end{equation}

\begin{lemma}\label{lem:pair}
There is a pair \(1\le i\ne j\le n\) for which \(R_{ij}\in L^{\times q}\)
whenever \eqref{eq:invariant} and the applicable extra conditions
\eqref{eq:five}, \eqref{eq:stay} hold.
\end{lemma}
\begin{proof}
If \(\UU^s=0\) this is immediate. We consider all remaining cases.

\smallskip\noindent\emph{The two pairs in \eqref{eq:five}.}
Here only \(R=R_{12}\) is needed. The identity
\(B_i(1/t)=B_i(t)/t^2\), together with the interchange of
\(\lambda_1,\lambda_2\) by \(\sigma_2\), gives \(\sigma_2 R=R^{-1}\).
At \(p=17\), \(\sigma_2\) acts trivially on \(\UU^s\) by the table.
Hence \([R]=0\).

At \(p=11\), first reduce \eqref{eq:linear} at \(\mathfrak l\).
For \(t=(u:v)\) in \(\PP^1(\F_{11})\), compare the two labels
under \(\delta_{11}\) of
\[
              (u-3^{\pm i}v)/(1-3^{\pm i})\qquad(i=1,2).
\]
Require equality whenever neither entry is zero. Of the twelve
slopes only \(1,-1\) pass. Initially \(1-t^5=-(z/y)^5\), so
\(t\equiv-1\) would make \(2\) a fifth power in \(\F_{11}\).
This proves the initial congruence in \eqref{eq:five}.

The class \([R]\) has \(G_5\)-index \(2\) by the action of \(\sigma_2\).
Its odd part vanishes by \(H_2=1\) and the odd unit calculation, so
\([R]\) has a real unit representative by the real class number check.
This representative lies in the kernel of all three blocks of the
unit test. Indeed \(\sigma_2 R=R^{-1}\), the depth formula makes \(R\)
a local fifth power above \(5\), and \(R\equiv1\bmod\mathfrak l\)
by \eqref{eq:five}. Replacing \(R\) by the unit changes it by a fifth
power of a local unit at the places above \(5\) and at \(\mathfrak l\).
Thus injectivity gives \([R]=0\).

\smallskip\noindent\emph{Linear residue tests.}
For a split place with data \((\ell,r)\) in \eqref{eq:ranks} or
\eqref{eq:more}, put \(w=\zeta\bmod\mathfrak l\). The same test
works with residue field \(\F_p\) when \(q\mid p-1\).
Enumerate \((u:v)\in\PP^1(\F_\ell)\) as possible reductions of \(t\).
For each \(1\le i\le n\) compare the two labels of
\[
                      (u-w^{\pm i}v)/(1-w^{\pm i}).
\]
When \eqref{eq:linear} holds, the labels must agree whenever neither argument vanishes.
If one vanishes use the label of the other. Write \(l_i\)
for the resulting label. Indeed, locally normalize \(t=u/v\) with
at least one of \(u,v\) a unit. The extended labels of the two
homogeneous linear factors agree even if one has positive valuation,
since their quotient is a \(q\)-th power. Hence
\[
             \delta_{\mathfrak l}(R_{ij})=2(l_i-l_j).
\]
This also handles the slope at infinity. At a split prime we may enumerate with
\(w=r^p\). Replacing \(w\) by \(w^a\) permutes the pairs up to
sign. On normalized vectors \(v_i=l_i-l_1\) the resulting map
is \(v_i\mapsto v_{[ai]}-v_{[a]}\), where brackets mean reduction
modulo sign. This is invertible and commutes with scalar multiplication.
For opposite-label differences the map is a signed permutation.
Changing the label base also multiplies every entry by a common
nonzero scalar, which preserves the orbit tests below.

For the eight pairs in \(\mathcal B\) with \(p\le19\) other than \((13,7)\), the routine \texttt{linear}
leaves exactly \(t=1,-1\) in the residue field. At a fixed place and
for a fixed \(i,j\), the labels on \(R_{ij}(\tau^a t)\) therefore
take at most two values, zero and the value at \(-1\).
No character in the table has \(\beta=1\), so
\(\sum_{a=0}^{p-2}\tau^a[R_{ij}]=0\). Because \(p-1<q\) for each
of these eight pairs, a sum of \(p-1\) such labels can be zero only
if every summand is zero. This holds at all places above \(\ell\).
Lemma~\ref{lem:detect} gives the result.

For \((13,7)\) the sieve at \(\ell=23297\) leaves \(74\) slopes.
The normalized vectors \((0,l_2-l_1,l_3-l_1)\) with distinct
entries form a set of \(18\) vectors. None has its entire orbit
under multiplication by \(3\) in that set, as checked by
\texttt{orbits}. Yet \(\tau\) acts on \(\UU^s\) by \(3\), so the
conjugates of any admissible \(t\) supply that orbit at a single
fixed place. Therefore some \(l_i=l_j\). Since the entire action
on \(\UU^s\) is scalar, Lemma~\ref{lem:detect} gives \([R_{ij}]=0\).

For \(p=29,\ q=11,17,19,31\), the linear sieve also gives exactly
\(1,-1\) in each row of \eqref{eq:more}. Here \(\tau\) acts by
\(-1\), so a nonzero label and its negative would both have to
occur among zero and a single other value. This is impossible.
For \((31,7)\), at \(1303,3907\) there are respectively \(2,14\)
admissible slopes and \(2,7\) distinct normalized vectors
\((l_i-l_1)_i\). In both sets only the zero vector has its
entire orbit under the scalar \(4\) by which \(\tau\) acts.
Thus all labels vanish at all these places. Lemma~\ref{lem:detect}
gives the result in these cases.

\smallskip\noindent\emph{The pair \((31,11)\).}
We first force equality of the opposite labels without assuming
\eqref{eq:linear}. For each slope take the vector of differences
between the labels at \(i\) and \(-i\). As the roots are distinct,
at most one linear factor can vanish. Allow any of the eleven labels
there. These vectors contain the actual labels of the ratios
\(A_i/A_{-i}\). There are \(781,2793\) distinct vectors at
\(683,2729\), respectively. Only zero has a full orbit under the
scalar \(8\) acting on \(\UU^{-s}\). Since \(t\mapsto\tau t\)
preserves the hypotheses, the actual differences vanish. The
linear test then leaves just \(1,-1\) at each prime.
All possible eigenvalues on \(\UU^s\) are nontrivial fifth roots,
so \(\sum_{j=0}^4\tau^j\) annihilates \([R_{ik}]\). The argument
with two possible labels now applies since \(5<11\). Thus
Lemma~\ref{lem:detect} applies using both primes.

\smallskip\noindent\emph{The pair \((19,13)\).}
Here we use the quadratic forms alone. Take \(\ell=6917,r=520\)
and \(w=r^{19}\). For each slope \((u:v)\) form the six labels
\[
            l_i=\delta\left(uv+
              \frac{(u-v)^2}{2-w^i-w^{-i}}\right)\quad(1\le i\le6).
\]
At most one argument vanishes. For it allow all thirteen labels,
so the actual extended label is always included. Subtract \(l_1\)
from each coordinate, giving the possible label vectors for the
ratios with reference index \(1\). In \texttt{vec} we may identify
reciprocal slopes because the forms are symmetric. There are \(3519\)
distinct vectors. Only the zero vector has its full orbit under
multiplication by \(3\) in the set. Indeed \texttt{orbits} tests
membership of \(3v,9v\) for every vector \(v\).
The only possible character is \([8,3]\). As above, conjugation by
\(\tau\) supplies the orbit, and a single place detects the classes.

Exactly the same quadratic test works at \((31,13),(31,19)\),
where the respective scalars are \(3,7\).
For \(q=13\) the two primes of \eqref{eq:more} give \(879,3284\)
vectors. For \(q=19\) there are \(1342,3698\). In each set
zero alone has its full scalar orbit. Thus the labels vanish at
both collections of places, which again detects the classes.

\smallskip\noindent\emph{The three rows of \eqref{eq:stay}.}
At \((29,7)\) the linear sieve gives \(10,20\) slopes at
\(2437,6091\). At \((31,5)\) it gives \(8\) slopes at \(311\)
and \(1,-1\) at \(31\). At each such prime \(\ell\), the only
survivor with \(t^q-1\) a \(q\)-th power including zero, or with
\(t=\infty\), is \(1\). This checks the initial condition.
Among the same linear sieve survivors only \(1\) has \(t^q=1\).
Under \eqref{eq:stay}, every \(R_{ij}\) reduces to \(1\) there,
hence has zero label. Use Lemma~\ref{lem:detect} and the evenness
in Proposition~\ref{prop:unram}.

At \((23,11)\), fix the place with \(\zeta\mapsto2\). For
\(a=1,2\) enumerate all slopes in \(\PP^1(\F_{23})\), using
\(w=2^a\) but always the same label \(2^{\delta(x)}=x^2\).
Let \(V_a\) be the set of difference vectors as in the case
\((31,11)\), allowing one free label at a zero factor.
The extended label vector \(v\) of the ratios \(A_i/A_{-i}\)
belongs to \(V_1\). Applying \(\sigma_2\) to the ratios changes
\(t\) to \(\sigma_2t\) and \(\zeta\) to \(\zeta^2\). By
Lemma~\ref{lem:wild} the new vector is \(2^9 v\).
The enumeration in \verb|wild_23_11.py| gives
\[
          |V_1|=123,\qquad V_1\cap2^{-9}V_2=\{0\}.
\]
Indeed \(V_2\) is the image of \(V_1\) under
\((v_1,\ldots,v_5)\mapsto(v_2,v_4,-v_5,-v_3,-v_1)\) and
\(2^{-9}=2\) in \(\F_{11}\).
Only \(t=1,-1\) can give zero in \(V_1\). This assertion holds
above every prime over \(23\). Indeed, replacing \(w\) by any
other primitive eleventh root merely permutes the entries up to
sign, in both enumerations. Initially \(-1\) is impossible since
\(2\) is not an eleventh power modulo \(23\). Again the only
survivor with \(t^{11}=1\) is \(1\). Finally \eqref{eq:stay}
forces \(R_{ij}\equiv1\) above \(23\), so Lemma~\ref{lem:wild}
gives the desired vanishing. This completes the proof.
\end{proof}

\begin{proposition}\label{prop:descent}
Pattern \textup{(D)} is impossible at the smaller primes.
\end{proposition}
\begin{proof}
Choose the pair from Lemma~\ref{lem:pair}, and write \(R_{ij}=u^q\) with \(u\in L^\times\).
Then \(t'=\N_{L/F}(u)^{(q+1)/2}/R_{ij}\in F\) satisfies
\(t'^{\,q}=R_{ij}\), since \(\N_{L/F}(R_{ij})=R_{ij}^2\).
The right side of \eqref{eq:depth} is nonzero,
so \(t'\ne1\), and \(t'\ne0\). At \(v\mid q\) one has \(t'\equiv1\)
in the residue field. The extension \(L/F\) is ramified of degree two
there, since \(s\) lies in the inertia group \(G_q\).
Thus \(v(1-t')\) is even and at least two. The binomial expansion of
\(1-t'^{\,q}\) now gives
\[
      q-1+D_v(t')=2D_v(t)-2,\qquad
      D_v(t')=2D_v(t)-q-1>D_v(t).
\]
For \(w\nmid q\) the coefficient \(1-\lambda_j/\lambda_i\) in
\eqref{eq:depth} is a unit. If \(w(t)<0\), the numerator
\((1-t)^2\) and denominator have equal valuations. Otherwise
\(w(1-t)\) and \(w(F_j(t))\) are multiples of \(q\) by the same
factorization as in Section~\ref{sec:small}. Hence \(t'\) satisfies
\eqref{eq:invariant}.

In the two cases of \eqref{eq:five}, \(\sigma_2t'=1/t'\) since
their \(q\)-th powers agree and \(\mu_q\cap F=\{1\}\).
For \(p=11,q=5\) the linear test in the lemma applies to \(t'\)
using \eqref{eq:invariant} alone, giving residue \(1\) or \(-1\)
at \(\mathfrak l\). Since \(t'^5=R_{12}\equiv1\bmod\mathfrak l\),
the residue must be \(1\). Thus \eqref{eq:five} is preserved.
For the three rows of \eqref{eq:stay}, \(t'^q=R_{ij}\equiv1\) at the
specified places. The residue tests just used to constrain possible
slopes rely on \eqref{eq:invariant} alone. Applied to \(t'\), they
give \(t'\equiv1\) there, preserving the extra condition.

The heights remain bounded during iteration. Indeed, use the homogeneous
pair \((\lambda_j F_i:\lambda_i F_j)\) with both forms homogenized.
The coefficients are integral and the sum of the absolute values of
the coefficients of either form at infinity is at most \(16\). Thus
\[
                    qh(t')\le 2h(t)+4\log2 .
\]
Since \(q>2\), iteration gives a uniform bound for \(h(t)\). On the
other hand \(h(t)+\log2\ge h((1-t)^{-1})\) is at least
\((\min_{v\mid q}D_v(t))\log q/(q-1)\), which tends to infinity by
the strict increase of the integral depths. This is impossible.
\end{proof}

\subsubsection{Completion of the proof of Theorem~\ref{thm:main}}\label{sec:finish-a}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix a prime \(5\le p\le31\). First let the exponent be a prime \(q\ge5\).
For \(q=p\) apply \cite[Theorem~1]{MZ}. For \(q\ge37\) the result
is proved in Section~\ref{sec:large}, using Theorem~\ref{thm:cut} and Proposition~\ref{prop:height}. For each remaining prime,
Proposition~\ref{prop:patterns} gives \textup{(D)} or \textup{(E)}.
Propositions~\ref{prop:eqsmall} and~\ref{prop:descent} exclude both.
Reversing the change of sign in \eqref{eq:signed} proves the assertion
for every prime exponent \(q\ge5\).

Now let \(n\ge5\) be an integer. For any divisor \(d\mid n\), a nontrivial
solution for \(n\) gives one for \(d\) by raising the coordinates to the
\(n/d\)-th power. The preceding argument therefore excludes every \(n\)
with a prime divisor \(q\ge5\). Otherwise \(n=2^a3^b\) and \(n\ge5\)
implies that \(6\), \(8\) or \(9\) divides \(n\). Proposition~\ref{prop:low}
in Section~\ref{sec:low} excludes all three exponents. For \(p=13\),
the same proposition also excludes \(n=3\) and \(n=4\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:cut}}\label{sec:uniform}
We combine Proposition~\ref{prop:height} with the positive lower bound on
heights from Lemma~\ref{lem:arch}. Here \(m\) denotes the exponent.

\begin{proof}[Proof of Theorem~\ref{thm:cut}]
Suppose a nontrivial point of height \(h\) exists. For any integer \(m\ge37\)
the factor \(0.0445m-0.95\) is positive. Inserting the lower bound
\(h>0.24\) of Lemma~\ref{lem:arch} in \eqref{eq:main} gives
\[
 m<\frac1{0.0445}\left(0.95+\frac{(3/2)\log p+10.4}{0.24}\right)
       <1000+141\log p.
\]
Indeed, the constant term and the coefficient of \(\log p\)
in the middle expression are respectively less than \(995.14\)
and \(140.45\). For \(p\le31\) the final bound is less than \(1500\).
For \(p\le31\) and \(m\ge37\), Proposition~\ref{prop:height} also gives
\(h\le((3/2)\log31+10.4)/(0.0445\cdot37-0.95)<22.33\).
The exponent bound is immediate for \(m<37\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:safe}}\label{sec:criterion}
We now allow any prime \(p\ge5\), with \(K=\Q(\zeta_p)\), and
any prime \(q\ge5\) different from \(p\). The following sufficient
conditions do not require the class number of \(K\) to be one.

\subsubsection{Criteria for a fixed conductor}
Kraus~\cite[\S1, Theorem]{Kraus} proved the second case of Fermat's
Last Theorem over \(K\) for primes \(q\ge5\) that are inert in \(K\)
and satisfy \(q\nmid h_{K(\zeta_q)}\). The following criterion retains
the class number hypothesis and allows \(q\) to split in \(K\).

\begin{proposition}\label{prop:class}
Put \(d=\ord_p(q)\) and \(L=\Q(\zeta_{pq})\).
Assume \(q\nmid\#\Cl(L)\). If either of the following conditions
holds, \(C_q(K)\) has only trivial points.
\begin{enumerate}
\item Neither \(d\) odd with \(q\equiv1\bmod3\) nor
\(d\equiv2\bmod4\) with \(q\equiv-1\bmod3\) holds.
\item There is a prime \(\ell\equiv1\bmod pq\) such that
\(C_q(\F_\ell)\) has only trivial points and, for a primitive
\(q\)-th root \(w\in\F_\ell^\times\), the values
\(1-w^i-w^{-i}\), \(1\le i\le(q-1)/2\), do not all represent
the same coset modulo \(q\)-th powers.
\end{enumerate}
\end{proposition}
\begin{proof}
By \eqref{eq:kummer}, \(\UU=0\) and the odd part of \(\SSS\)
comes solely from \(\mu_q\). Hence \(c_2=\bar c_2\),
\(c_3+\bar c_3=0\), and \(c_1+\bar c_1\) is constant, directly
from the action of \(G_q\), conjugation and the trivial \(G_p\)-action
on \(\mu_q\). This does not use semisimplicity of \(G_p\).
The proof of Proposition~\ref{prop:patterns} gives (D) or (E),
with inversion in (E). In (D), the local calculations in
\eqref{eq:invariant} and \eqref{eq:depth} hold for every prime \(q\ge5\)
with \(q\ne p\), and put each \([R_{ij}]\) in \(\UU^s\) at every step.
Since \(\UU=0\), each ratio is a \(q\)-th power and we can perform the
descent of Section~\ref{sec:descent} without additional residue
conditions. The bounded-height argument there excludes (D).

Condition 1 excludes (E) by Frobenius. Under condition 2, permute the
coordinates so that \(t=0\) after reduction at \(\ell\). In (E), the
calculation in Section~\ref{sec:small} gives
\([J_i/J_j]\in\UU^s=0\) for all \(q\ge5\) with \(q\ne p\), since the
valuations away from \(q\) are divisible by \(q\) and the depth above
\(q\) is at least \(q+1\). The ratios are thus \(q\)-th powers,
contradicting the distinct cosets at \(t=0\).
\end{proof}

The full class group condition is too restrictive to impose at
every exponent. For example, if \(q\mid h_{\Q(\zeta_q)}\) and
\(q\nmid p-1\), the \(q\)-torsion survives extension to \(L\),
since the norm after extension acts by \(p-1\). The next test
only needs selected characters and the class number of \(K\).

\begin{proposition}\label{prop:characters}
Suppose \(q\ge37\), \(q\nmid (p-1)h_K\), and the tests of
Section~\ref{sec:ch} give \(H_1=H_2=1\) and a nonzero scalar
at \(i=3\) for \(f=q\). Then \(C_q(K)\) has only trivial points if
\[
 (0.0445q-0.95)\left(\frac q4\log(q/3)-\log2\right)
                    >\tfrac32\log p+10.4 .
\]
\end{proposition}
\begin{proof}
The \(H_2\) test gives \(c_2=\bar c_2\) for each cyclic ordering.
The \(H_1\) test makes \(c_1+\bar c_1\) constant, and the scalar
test gives \(\sum c_3=0\) over the components since \(q\nmid p-1\).
These are precisely the hypotheses in the \(H_1=1\) argument
of Section~\ref{sec:red}. They give (D) or (E) with conjugate
inversion in (E), independently of the numerical range of the table.
In (D) we obtain \(h\ge(q-1)\log q-\log2\). In (E) we use
\(q\nmid h_K\) as in Section~\ref{sec:large} to obtain
\eqref{eq:amp}. Both bounds contradict Proposition~\ref{prop:height}.
\end{proof}

\subsubsection{Safe prime conductors}
\begin{proposition}\label{prop:safe}
Suppose \(p=2r+1\) with \(r\) prime. For \(37\le q<r\),
there is no nontrivial point over \(K\) if
\[
 (0.0445q-0.95)\log\!\left(\frac{\min(q,\sqrt p)}{2}\right)
                  > 3\log p+20.8 .
\]
\end{proposition}
\begin{proof}
Let \(\sigma=\operatorname{Frob}_q^2\) in \(\Gal(K/\Q)\).
The order of \(q\) modulo \(p\) is \(r\) or \(2r\)
since \(1<q<p-1\). Thus \(\sigma\) has order \(r\). The abelian Galois group gives the
same Frobenius element at every place above \(q\).
At each of these places, the projective reduction of a putative
point \(P\) is fixed by \(\sigma\). Indeed a zero coordinate
gives a rational reduction, and otherwise the other ratios are
rational functions of a root of \(M_q\), of degree at most \(q-3\).
The degree of that root divides \(r\) or \(2r\) and is less
than \(r\), so it is \(1\) or \(2\). Here we use signed coordinates
and the calculation modulo \(q^2\) in Section~\ref{sec:red}.

If \(\sigma P\ne P\), take a nonzero minor of the two coordinate
vectors. Its absolute value is at most the product of their local
maximum norms, with a factor \(2\) at infinity and a saving \(1/q\)
at every place over \(q\) by equality of the reductions. Thus
\(2h(P)+\log2\ge\log q\) by the product formula. If \(\sigma P=P\),
the point is defined over the quadratic subfield. A rational point
would also lie in \(C_q(\Q(\zeta_{13}))\), where the prime-exponent
part of Theorem~\ref{thm:main} excludes it. Compare \(P\) with its
nontrivial quadratic conjugate. The unique place over \(p\) in that field
is totally ramified, so the same minor argument gives
\(2h(P)+\log2\ge(\log p)/2\). In both cases Proposition~\ref{prop:height}
contradicts the stated inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:safe}]
Put \(Q_p=68\log p/\log\log p\). For sufficiently large \(p=2r+1\)
we have \(37\le Q_p<\sqrt p<r\) and \(r>1000+141\log p\).
Thus Theorem~\ref{thm:cut} deals with \(q\ge r\).
For \(Q_p\le q<r\), the left side of the inequality in
Proposition~\ref{prop:safe} is increasing in \(q\). At the real
threshold \(Q_p\) it equals
\[
 (0.0445 Q_p-0.95)\log(Q_p/2)
    =(0.0445\cdot68+o(1))\log p=(3.026+o(1))\log p ,
\]
since \(\log(Q_p/2)=\log\log p-\log\log\log p+\log34\).
This exceeds \(3\log p+20.8\) for sufficiently large \(p\).
Proposition~\ref{prop:safe} now gives the conclusion.
\end{proof}

\subsection{Classical Fermat's Last Theorem}\label{sec:flt}
The case \(p=13\) of Theorem~\ref{thm:main} immediately implies
Fermat's Last Theorem over \(\Q\), since \(\Q\subset\Q(\zeta_{13})\).
We record a deduction that uses only the prime-exponent part proved
above and the classical descents for exponents three and four. In
particular it is independent of Section~\ref{sec:low}.

\subsubsection{Deduction from the prime-exponent result}
\begin{proof}[Deduction over \(\Q\)]
Suppose \(x^n+y^n=z^n\) with \(n\ge3\) and \(x,y,z\in\Q^\times\).
If a prime \(q\ge5\) divides \(n\), then
\[
         (x^{n/q})^q+(y^{n/q})^q=(z^{n/q})^q
\]
gives a nontrivial point over \(\Q(\zeta_{13})\), contrary to the
prime-exponent argument above. For \(q=13\) one may use Kummer's
theorem directly, since \(13\) is regular \cite[Chapter~5]{Weston}.
If no such prime divides \(n\), then either \(3\mid n\) or \(n\) is
a power of two divisible by four. For the corresponding divisor
\(d\in\{3,4\}\), raise the coordinates to the power \(n/d\) and clear
denominators. This contradicts the classical descent for exponent
three \cite{Salamon} or four \cite[Theorem~3.1]{Conrad}.
\end{proof}

This deduction uses the spectral inequality \cite[Theorem~5]{MZ}
but no modularity theorem for elliptic curves, level lowering or
theorem of Kato. The underlying spectral work also yields classical
Fermat's Last Theorem through Beal's conjecture \cite{Lean}.
The deduction here uses neither Beal's conjecture nor its consequence
over \(\Q\) as an input.

\subsubsection{A direct height bound for rational solutions}\label{sec:direct-rational}
One can also bypass the finite checks of
Sections~\ref{sec:test-table}--\ref{sec:descent}. All primes \(5\le q<37\)
are regular, so Kummer's theorem treats them \cite[Chapter~5]{Weston}.
Suppose now that a nontrivial rational solution exists for an odd prime
\(q\ge37\). After clearing
denominators, rearranging signs and removing common factors, write
\[
      a^q+b^q=c^q,\qquad 0<a\le b<c,\qquad \gcd(a,b)=1 .
\]
Put \(h=\log c\). Since \(b\le c-1\) and \(c^q\le2b^q\),
\[
       q/c<q\log(c/b)\le\log2,\qquad c>q/\log2.
\]
Moreover \(a^q\ge q b^{q-1}\) and \(b^q\ge c^q/2\), whence
\[
       (abc)^q\ge q b^{2q-1}c^q
          \ge q\,2^{-2+1/q}c^{3q-1}>c^{3q-1}.
\]

Apply the notation of Sections~\ref{sec:spectral} and~\ref{sec:loss}
over \(F=\Q(\zeta_{13})\) to \(Q=(a^q:b^q)\). The three determinants
are \(b^q,-a^q,c^q\). At each \(v\mid\ell\), choose a determinant of
smallest absolute value and take its full proximity in \eqref{eq:choice}.
Pairwise coprimality gives
\[
 c_v=q\,\ord_\ell(abc)\log\ell,\qquad
 \mathcal C=q\log(abc)>(3q-1)h,\qquad h(Q)=q\log b\le qh .
\]
Thus \eqref{eq:stab} holds, since
\((q-1)h>2\log2+3/2\). At \(13\), Lemma~\ref{lem:cost} bounds the
cost by \(\log13\). At every other prime, including \(2\), the field
is unramified. The cost is zero for \(c_v=0\), and otherwise
\(\eps_v=\log\ell\) and \(c_v\ge q\log\ell\). By \eqref{eq:triangle},
\[
 \sum_{\substack{v\nmid\infty\\v\nmid13}}n_v E_v
 \le\frac{3}{2q}\sum_{\ell\mid abc}\log\ell
 \le\frac{9}{2q}h .
\]
As \(d_F=12\), inequality \eqref{eq:cost} now gives
\[
 \left(0.089q-0.363-\frac{9}{2q}\right)h
      < 7+\tfrac12\log12+\log13 <10.81.
\]
Replacing \(h\) by its lower bound \(\log(q/\log2)\) gives an
increasing function of \(q\ge37\), already greater than \(11.16\)
at \(37\). This contradiction treats all such primes at once.

\subsection{Verification of the finite calculations}\label{sec:verification}
The archive \texttt{Fermat-computations.zip} (Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25676579}{10.5281/zenodo.25676579})
contains four Python scripts and sample outputs. Unpack the archive and
run the following commands from the directory containing all four scripts.
Use Python~3.8 or later with assertions enabled. Only the standard library
is required.
\begin{verbatim}
python3 verify_small_exponents.py
python3 verify_nine_fields.py
python3 audit_nine_fields.py
\end{verbatim}
The first script verifies the examples and the \(389\) central-value
bounds in Section~\ref{sec:low}. The second checks the character
tests, real unit matrices, auxiliary primes and residue enumerations
in Section~\ref{sec:proof-a}. It imports \verb|wild_23_11.py|
for the pair \((23,11)\). The third checks the even coefficient
polynomials and compares the character tests with \(7{,}286\) matrix
calculations. It uses a multiplier chosen by the Chinese remainder
theorem and the action on residues modulo sign to compute the matrix
ranks independently of the polynomial gcd calculation.
The computations certify the finite tests used here. The proof has
not been formally verified.

\begingroup
\renewcommand{\bibliofont}{\small}
\hypersetup{urlcolor=black}

\endgroup
\end{document}